%% file: Iplus.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,array}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Mendusic},pdftitle={First-moment corrections and CM evaluations on seven real families of trinomial series}}
\newcommand{\sub}[1]{\subsection*{#1}}
\newcommand{\call}[1]{\par\smallskip\noindent #1\par\smallskip}
\newcommand{\Cen}{\binom{2n}{n}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bn}{\tbinom{2n}{n}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{\theta}
\newcommand{\LL}{\mathcal L}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\poly}{(x+3)^3(2x+3)}
\title[First-moment corrections and CM evaluations]{First-moment corrections and CM evaluations on seven real families of trinomial series}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
We classify the first moments on all open real components of strict angular convergence for seven trinomial curves. Five curves have a second component. On each, the differential identity valid at the origin acquires a positive algebraic term divided by $\pi$. We prove the identity N16, previously recorded numerically, by determining the local branch at a singular corner. We determine the unweighted periods on all five second components, including a continuation through a gap in convergence. On three Fricke arcs the period contribution to a suitable linear weight cancels at every regular point of complex multiplication. The remaining algebraic term yields infinite families of series for $1/\pi$. A rational period-space argument also determines the two modular arcs of the separated level-fourteen branch.
\end{abstract}
\maketitle
\begingroup\footnotesize\tableofcontents\endgroup

\section*{Introduction}
The terms of the series in \emph{Seven Lines} \cite{SL} are geometric multiples of products of three coefficients
\[
 T_n(b,c)=[u^n](u^2+bu+c)^n,\qquad T_n(2,1)=\Cen .
\]
Write $F(x)=\sum_{n\ge0}a_n(x)$, $J(x)=\sum_{n\ge0}n a_n(x)$ and $\theta=x\,\dd/\dd x$. Theorem B of \cite{SL} transfers a linear weight to a derivative along the specified curve near the origin. Does that transfer survive if the same summands converge on a disconnected interval? The answer determines which series for $1/\pi$ one obtains by complex multiplication (CM). For strict convergence we require the maximum modulus of the angular integrand base to be less than one, as in Section~\ref{sec:3}.

\sub{Main results}
\begin{introtheorem}[Real first moments]\label{main:A}
For each of the seven sequences and rational functions $\alpha,\beta$ in Section~\ref{sec:2}, the complete list of open real components of strict convergence is the table in Section~\ref{sec:3}. On each such component both sums are absolutely convergent and
\[
 J=\alpha F+\beta\theta F+Q/\pi,\qquad Q^2\in\mathbb Q(x).
\]
The five second components have the positive $Q$ displayed there. On every component containing zero, $Q=0$.
\end{introtheorem}
\begin{introcorollary}[N16]\label{main:B}
The absolutely convergent series of \cite[Remark 8.4]{SL} satisfies
\[
 \sum_{n\ge0}\frac{140n+39}{(-60000)^n}T_n(2,49)T_n(24,294)^2
 =\frac{5750\sqrt3}{63\pi}.
\]
\end{introcorollary}
\begin{introtheorem}[Real branches and cancellation]\label{main:C}
On the intervals of Theorem~\ref{thm:connection} for VII-2a, VII-2b, VIII-6 and IX-6, let $T=R(x)=X_\ell(\ii y)$, $y>1/\sqrt\ell$, with the data of Section~\ref{sec:notation}. The unweighted second branch satisfies
\[
 F=\rho Z_\ell(T)(a+b y^2),
\quad (a,b)=(1/8,1/4),\ (1/18,1/9),\ (1/6,1),\ (2/9,2/3)
\]
respectively. For each of the first three lines, on the arcs of Theorem~\ref{thm:arc}, every rational real part of the specified CM lift gives the algebraic weight $A$ of \eqref{eq:cm-A} and the evaluation
\[
 \sum_{n\ge0}(n+A)a_n(x)=Q(x)/\pi.
\]
Each arc gives infinitely many distinct summand sequences.
\end{introtheorem}

\begin{introtheorem}[The separated level-fourteen branch]\label{main:D}
On VII-14b put $a=(1+2\sqrt2)/7$ and use the two lifts and the normalization $(u,v,\rho,g,A)$ of Theorem~\ref{thm:arc14}. Every rational $u$ on these arcs gives
\[
 \pi\sum_{n\ge0}(n+A)a_n(x)=
 \begin{cases} Q(x),&1/2<x<a,\\
 Q(x)-\rho\beta(3u-1)/(vg),&a<x<c .
 \end{cases}
\]
\end{introtheorem}
\clearpage\section*{Proof strategy and dependencies}
The local data serve two different purposes. The jump of the first moment fixes $Q$, whereas the value and two derivatives of the unweighted jump determine the continued period. Even for the same rational pullback, using the unmodified period can give an incorrect answer. Section~\ref{sec:11} exhibits the two contributions to N16 separately.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\footnotesize,align=center,draw,rounded corners=2pt,minimum height=10mm,inner sep=3pt,text width=40mm}, ext/.style={draw=citeblue,dashed},main/.style={thick,fill=black!6},arr/.style={-{Stealth[length=2mm]}}]
\node[ext] (s) at (0,0) {Seven curves and\\cusp data \cite{SL}};
\node (b) at (5.05,0) {Strict intervals\\\S\S\ref{sec:2}--\ref{sec:4}};
\node[ext] (m) at (10.1,0) {Modular methods\\\cite{CCY,HSY,CCL}};
\node (c) at (0,-1.75) {VIII-6 corner and\\orders 4, 6, \S\S\ref{sec:5}--\ref{sec:8}};
\node (d) at (5.05,-1.75) {Remaining equations\\and jets, \S\S\ref{sec:12}--\ref{sec:15}};
\node (n) at (10.1,-1.75) {CM inputs and lift\\\S\S\ref{sec:9}--\ref{sec:10}, \S\ref{sec:cert}};
\node[main] (e) at (0,-3.55) {Corollary~\ref{main:B}, N16\\and endpoint, \S\ref{sec:11}};
\node (r) at (5.05,-3.55) {VII-14b at $x=1$\\\S\ref{sec:16}};
\node (j) at (10.1,-3.55) {Three further jumps\\\S\ref{sec:conn}};
\node[main] (a) at (5.05,-5.35) {Theorem~\ref{main:A}\\real-cycle corrections};
\node[main] (f) at (10.1,-5.35) {Theorem~\ref{main:C}\\\S\S\ref{sec:conn}--\ref{sec:arc}};
\foreach \from/\to in {s/b,s/c,b/c,b/d,m/n,c/e,d/r,e/r,d/j,n/j,r/a,j/f,a/f} \draw[arr] (\from)--(\to);
\draw[arr] (n.south west) -- ++(-0.4,-0.28) -| ($(e.north)+(1.15,0)$);
\draw[arr] (e.south) |- (a.west);

\node[ext] (r3) at (0,-7.25) {Rational periods\\\cite{K3II}};
\node (anchor) at (5.05,-7.25) {Level $42$ comparison\\and sign, \S\ref{sec:vii14b}};
\node[main] (vii) at (10.1,-7.25) {Theorem~\ref{main:D}\\two further arcs};
\draw[arr] (r3)--(anchor);
\draw[arr] (anchor)--(vii);
\draw[arr] (a.south east)--(vii.north west);
\end{tikzpicture}
\end{center}
Dashed nodes mark inputs or methods from other works, thin borders mark intermediate calculations and heavy borders mark the main results. The rational period argument for Theorem~\ref{main:D} enters only in Section~\ref{sec:vii14b}. The modular calculation for VIII-6 enters both the argument for N16 and the endpoint value used for VII-14b. Sections~\ref{sec:17}--\ref{sec:20} give independent checks using differential systems and classical evaluations. Section~\ref{sec:examples} develops explicit specializations. Section~\ref{sec:code} records the finite verifications.
\section{How the question arose}\label{sec:1}
\sub{Starting observations}
The seven curves, their modular parameters, the rational functions $\alpha,\beta$ and the transfer at the origin belong to \cite{SL}. That preprint reports a computational search. Its equation (8.3) and Remark 8.4 record two numerical observations on VIII-6 beyond $w=3/5$, namely the proposed factor $1/6+y^2$ for the unweighted sum and the evaluation
\[
 \sum_{n\ge0}\frac{140n+39}{(-60000)^n}T_n(2,49)T_n(24,294)^2
 =\frac{5750\sqrt3}{63\pi}.\tag{N16}
\]
It also identifies the contact points on VII-2a and VII-2b. In particular, the value at $x=2$ on VII-2a is half the naive modular prediction, and $x=1/12$ on VII-2b gives the same summands as $x=2/9$ on VII-2a. These observations preceded the present work.
\sub{From N16 to a function}
The first step was to keep $x$ variable and study the difference $R=J-\alpha F-\beta\theta F$. Multiplying $R$ by the explicit factor $C/x$ of §5 led to a polynomial candidate proportional to $(x+3)^3(2x+3)$. A differential certificate tests that candidate, but does not determine the multiplier supplied by the series. The sign of a square root in a corner integral determines it. We give the original logarithmic calculation in §§7--8 and a second calculation using a triangular change of variables in §§14--15.

We next examined the six remaining curves. We split the real axis at the roots controlling the maximum modulus of the integrand, evaluated the residual on separated intervals and used algebraic factors and polynomial interpolation to suggest formulas. The resulting candidates were tested by exact row elimination and finite local expansions. The companion script \texttt{interpolate.py} replays this search with the final scale factors made explicit. Its coefficients are conjectural until verified. No fitted value is used as a proof of an equality.
\sub{What was added later}
Only after this calculation did comparison with the literature lead to the first-order argument of §17 and the application of Hughes in §20. We retain both routes so that the choice of branch and the sources of the normalization constants can be checked separately. For the three nonzero cases of type VII, known classical evaluations suffice to fix those constants once the first-order equations have been established.
\sub{Scope of the contribution}
The contributions include the component-by-component formula, the level-six matching calculation and the additional real branches. Thus we obtain the unweighted solution on every second component, using limits at the intervening critical points. The scalar calculations in Sections~\ref{sec:5}--\ref{sec:16} and \ref{sec:conn} do not require the geometric period-space result used for VII-14b later in the paper. We make no priority claim for the underlying differential systems, the classical estimates and evaluations, Sun's series, or the numerical formulation of N16. None of the specializations in §18 reclassifies the fifteen series N1--N15 of \cite{SL}. We do not assert a theorem for arbitrary trinomial curves.

\section{The seven curves and their transfer coefficients}\label{sec:2}
Write $T_n(b,c)=[u^n](u^2+bu+c)^n$. The following data are from \cite[Tables 1 and 4, Theorem B]{SL}. In each row $r$ or $z$ is local to that row. We use limits at removable singularities.

\par{\small
\begin{tabular}{@{}lp{12.8cm}@{}}
VIII-6 & $T_n(1-x,1)\,T_n(B,9B)^2\,r^n$,\quad $B=(3-x)(9+x)$,\quad $r=\dfrac{x}{B\,(3+x)^4}$\\[7pt]
VII-14a & $\bn\,T_n(1+x^2,x^2)^2\,r^n$,\quad $r=\dfrac{x}{(1+x)^3(1-3x+4x^2)}$\\[7pt]
VII-14b & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{x^2(2x-1)^2}{(x-1)^2(7x^2-2x-1)}$,\quad $z=\dfrac{-x(x-1)^2(7x^2-2x-1)}{(2x+1)(5x^2-1)^2}$\\[7pt]
VII-2a & $\bn\,T_n(2-x,2)^2\,r^n$,\quad $r=\dfrac{x}{4(1+x)(2+x)^2}$\\[7pt]
VII-2b & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{-(3x-1)^4}{3(4x-1)(6x-1)^2}$,\quad $z=\dfrac{3x(4x-1)(6x-1)^2}{(3x+1)^2(12x^2-1)}$\\[7pt]
VII-34 & $\bn\,T_n(1,u)^2z^n$,\quad $u=\dfrac{4x(x+2)}{(x^2+2x+4)^2}$,\quad $z=\dfrac{x^2(x^2+2x+4)^2}{4(x-2)^2(x^2-2)^2}$\\[7pt]
\end{tabular}
\par For IX-6 take $\binom{2n}n T_n(\beta_1,1)T_n(\beta_2,1)(\beta_1+\beta_2)^{-2n}$.
\[
\begin{gathered}
\beta_1=\frac{2x^5+12x^4-2x^3+5x^2+1}{x\,(x^2-x+1)^2},\qquad\beta_2=-\frac{2x^4-4x^3-6x^2+8x-1}{(x^2-x+1)^2},\\
\beta_1+\beta_2=\frac{16x^4+4x^3-3x^2+x+1}{x\,(x^2-x+1)^2},
\end{gathered}
\]
\sub{The rational functions in the transfer} For the first six lines use the table below.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcc@{}}\toprule
Line & $\alpha$ & $\beta$\\\midrule
VIII-6 & $\dfrac{-x^2(5x^3-3x^2+531x+891)}{27(x+3)(5x-3)(13x+9)}$ & $\dfrac{(x-3)(x+9)(5x^2+36x+27)}{27(5x-3)(13x+9)}$\\[7pt]
VII-14a & $\dfrac{-8x(4x^2-3x+1)}{7(3x-1)(5x^2-2x+1)}$ & $\dfrac{(x-3)(x+1)(4x^2-3x+1)}{7(3x-1)(5x^2-2x+1)}$\\[7pt]
VII-14b & $\dfrac{8x(2x+1)(3x-1)(x^2-2x-1)}{7(x+1)(3x+1)(19x^3-x^2-3x+1)}$ & $\dfrac{(2x+1)(5x+3)(5x^2-1)(7x^2-2x-1)}{7(x+1)(3x+1)(19x^3-x^2-3x+1)}$\\[7pt]
VII-2a & $\dfrac{-4x^2(x+1)}{(3x+2)(7x^2+4x-4)}$ & $\dfrac{(x+1)(x+2)(x^2-4x-4)}{(3x+2)(7x^2+4x-4)}$\\[7pt]
VII-2b & $\dfrac{-24x^2(12x^2-1)(36x^3-6x^2-4x+1)}{(2x+1)(3x-1)^3(6x+1)(72x^2+18x-1)}$ & $\dfrac{(3x+1)(4x-1)(12x^2-1)(6x^2-3x-1)}{(2x+1)(3x-1)^2(6x+1)(72x^2+18x-1)}$\\[7pt]
VII-34 & $\dfrac{x^2(x+1)(x^4+4x^3-36x^2-16x+80)}{136(x-1)(x+2)(x^3-x-2)}$ & $\dfrac{-(x-2)(x^2-2)(x^3+2x^2+6x-12)}{68(x-1)(x^3-x-2)}$\\[7pt]
\bottomrule\end{tabular}
\end{center}\par For IX-6 use
\[
\begin{aligned}
\alpha&=\frac{-2x\,a(x)}{D_0\,(x^2-x+1)^3},\\
D_0&=3\,(2x+1)(4x+1)(4x^2+2x+1)(8x^2+4x-1)(16x^2-4x+1),\\
\beta&=\frac{2(4x^3+1)(16x^4+4x^3-3x^2+x+1)(32x^5+40x^4-16x^3-7x^2-2x-1)}{D_0\,(x^2-x+1)^2},\\
a(x)&=1024x^{13}-8192x^{12}+7680x^{11}+4624x^{10}-4712x^9+2646x^8+2112x^7\\&\qquad{}-372x^6+288x^5+469x^4+37x^3-24x^2+13x+1.
\end{aligned}
\]}

\section{The component theorem}\label{sec:3}
For independent uniform angles $t_j$ on $[0,\pi]$, let $P$ be the product of the three factors $b_j+2\sqrt{c_j}\cos t_j$ and the base in §2. Use $(2,1)$ for a central binomial factor. Put $\varkappa=\max|P|$, using the continuous extensions of §4. In this paper \emph{strict convergence} means $\varkappa<1$. This convention avoids any assertion about conditional convergence at a boundary.
\call{\textbf{Theorem 1.} For real $x$ on the intervals below both series converge absolutely, and
\[
  \sum_{n\ge0}(A+Bn)a_n=(A+B\alpha)F+B\beta\theta F+BQ/\pi
\]
for all constant weights $A,B$. The table lists every open component of strict convergence. On the first component $Q=0$. On the second component $Q$ is given below.}
\begin{center}\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}\toprule
Line & $Q=0$ & $Q>0$\\\midrule
VIII-6 & $(l_1,3/5)$ & $(3/5,\infty)$\\
VII-14a & $(l_2,1/7)$ & ---\\
VII-14b & $(l_3,(2\sqrt2-1)/7)$ & $(1/2,c)$\\
VII-2a & $(l_4,w_a)$ & $(w_a,\infty)$\\
VII-2b & $(l_5,w_b)$ & $(w_b,d)$\\
VII-34 & $(l_6,(7-\sqrt{17})/8)$ & ---\\
IX-6 & $(l_7,e)$ & $(f,g)$\\\bottomrule
\end{tabular}\end{center}
\[
 w_a=\frac{4\sqrt2-2}{7},\quad w_b=\frac{\sqrt{17}-3}{24},\quad
 W=16x^4+4x^3-3x^2+x+1,\quad D=x^2-x+1.
\]

Here $D$ and $W$ are polynomials used for IX-6. All roots in the following formulas are positive real roots on their indicated intervals.
\begin{align*}
 Q_{\rm VIII-6}&=\frac{8\sqrt3\,x(x+3)^2(2x+3)}{27(5x-3)(13x+9)},\\
 Q_{\rm VII-14b}&=\frac{2(3x-1)(5x^2-1)^2}{7(x+1)(3x+1)(19x^3-x^2-3x+1)}
 \left(\frac{2x+1}{2x-1}\right)^{3/2},\\
 Q_{\rm VII-2a}&=\frac{x(x+1)^{3/2}(x+2)^2}{(3x+2)(7x^2+4x-4)},\\
 Q_{\rm VII-2b}&=\frac{4x(3x+1)^2(1-12x^2)^{3/2}}
 {\sqrt3(2x+1)(1-3x)^3(6x+1)(72x^2+18x-1)},\\
 Q_{\rm IX-6}&=\frac{4\sqrt3\,x(8x^3+2x^2-2x+1)W^2}
 {3(4x+1)(4x^2+2x+1)(8x^2+4x-1)(16x^2-4x+1)D^3}.
\end{align*}

The same zero identity cannot acquire a nonzero right side by analytic continuation of the identity itself. It is the selection of functions by summation on the second interval that changes. For IX-6 we distinguish the integral on the intervening gap from the series.

\section{Locating the real components}\label{sec:4}
Expansion of the angular integral gives $T_n(b,c)=\mathbb E(b+2\sqrt c\cos t)^n$ and $a_n=\mathbb E P^n$. The bound $|a_n|\le\varkappa^n$ persists locally with a common constant less than one for complex parameters near a strict point. The Weierstrass theorem then permits local differentiation.
\sub{Formulas for the maximum}
For VII write $\binom{2n}n z^nT_n(b,u)^2$ with $z=r$ where needed. Then
\[
 \varkappa=4|z|\begin{cases}(|b|+2\sqrt u)^2,&u\ge0,\\ b^2-4u,&u<0.\end{cases}
\]
At a pole of $u$ with $b=1$ the coefficients are polynomials in $z,zu$ by homogeneity. The limiting bound is $16|zu|$, and a local majorant follows from $4(\sqrt{|z|}+2\sqrt{|zu|})^2$. For VIII-6 use $T_n(B,9B)^2=B^nT_n(\sqrt B,9)^2$, a polynomial identity by parity. Thus
\[
 \varkappa=\frac{|x|(|1-x|+2)}{(x+3)^4}
 \begin{cases}(6+\sqrt B)^2,&B\ge0,\\36-B,&B<0.\end{cases}
\]
For IX-6 set $U=xD^2\beta_1$, $V=D^2\beta_2$, $W=U+xV$. The integrand base is
\[
 P=\frac{1+\cos t_0}{2}\frac{4x(U+2xD^2\cos t_1)(V+2D^2\cos t_2)}{W^2}.
\]
It is affine in each cosine separately, so the four values with $t_0=0$ and each other cosine equal to $\pm1$ suffice. This expression also handles zeros of $UV$.
\sub{Algebraic endpoints}
Each named endpoint is the unique root of $\varkappa=1$ within $10^{-7}$ of the indicated decimal for its row.
\[
\begin{array}{lll}
l_1=-0.161270695\ldots & l_2=-0.140671212\ldots & l_3=-0.155057966\ldots\\
l_4=-0.125279887\ldots & l_5=-0.013693273\ldots & l_6=-0.780776406\ldots\\
l_7=-0.052955514\ldots & c=1.671735730\ldots & d=0.280343713\ldots\\
e=0.146147986\ldots & f=0.751092404\ldots & g=2.741553781\ldots
\end{array}
\]

The script \texttt{regions.py} splits signs before squaring. For example, with $p=4z$ and $u\ge0$, require both $A=1-|p|(b^2+4u)>0$ and $A^2>16p^2b^2u$. For each row it isolates the real roots of the square-free least common multiple of the sign polynomials and tests a rational point in each intervening cell. The internal cuts are checked by substitution, including zeros of the base. The only internal equalities between two strict cells are $3/5,w_a,w_b$ on the respective curves. These three points are excluded. This proves the interval assertion.

\section{The branch on VIII-6}\label{sec:5}
We give the original proof of the first case, including the modular argument needed for (N16). Throughout §§5--11 symbols are local to VIII-6. In particular $D$ now denotes an Euler derivative and $K_1$ is the function called $Q_{\rm VIII-6}$ in Theorem 1.
Write $T_n(b,c)=[u^n](u^2+bu+c)^n$, $B=(3-x)(9+x)$ and $w=3/5$. For $0<x<3$ put
\[
 a_n(x)=\left(\frac{x}{B(x+3)^4}\right)^n T_n(1-x,1)T_n(B,9B)^2,\quad
 F=\sum_{n\ge0}a_n,\quad J=\sum_{n\ge0}n a_n.
\]
Let $\T=x\,\dd/\dd x$, $D=X\,\dd/\dd X$, and use the following functions of the line
\[
 X=\frac{x^2}{(x+9)(5x+9)},\qquad \rho=\frac{(x+3)^2}{\sqrt{(x+9)(5x+9)}}.
\]
\[
\begin{aligned}
 C&=27(x+3)(5x-3)(13x+9),\\
 C\alpha&=-x^2(5x^3-3x^2+531x+891),\\
 C\beta&=(x-3)(x+9)(5x^2+36x+27)(x+3).
\end{aligned}
\]
The level-six equation is $\LL Z=0$, with $Z(0)=1$ and $Z$ analytic at zero, where
\[
 G=(1+4X)(1-32X),\quad H=8X+96X^2,\quad
 \LL=G D^3+\tfrac32(DG)D^2+(\tfrac12D^2G-H)D-\tfrac12 DH .
\]
The coefficient recursion has diagonal $n^3$ for $n>0$. Section 9 identifies this solution with $Z_6$ and defines $y=y(X)>1/\sqrt6$ by the inverse of the modular function $M(\ii y)=X$.

\call{\textbf{Theorem 2.} On $0<x<w$ one has $F=\rho Z(X)$ and $J=\alpha F+\beta\T F$.
On $w<x<3$ the two sums satisfy
\[
 \boxed{\quad F=\rho Z(X)\left(\tfrac16+y^2\right),\qquad
 J=\alpha F+\beta\T F+\frac{K_1(x)}{\pi}\quad}
 \]\[ K_1(x)=\frac{8\sqrt3\,x(x+3)^2(2x+3)}{27(5x-3)(13x+9)} .
\]
Both series converge absolutely there.}

At $w$ the unweighted series converges to $\rho(w)Z(1/320)$ while the first moment diverges. More precisely, Section 8 gives
\[
 F'(w+)-F'(w-)=-\frac{15\sqrt3}{8\pi},\qquad
 \lim_{x\to w}|x-w|\,J(x)=\frac{216\sqrt3}{625\pi}.
\]
The point $w$ separates two analytic expressions for the sums. The proof compares their local expansions by means of scalar differential equations that are ordinary at $w$. The original first-order system is singular there.

\section{Two scalar differential equations}\label{sec:6}
\sub{Absolute convergence}
To analyze convergence near the contact we use the angular representation once more. The constant term integral gives $T_n(b,c)=\pi^{-1}\int_0^\pi(b+2\sqrt c\cos t)^n\,\dd t$. By homogeneity, $a_n=[x/(x+3)^4]^n T_n(1-x,1)T_n(\sqrt B,9)^2$. Hence $|a_n|\le g^n$ with
\[
 g=\frac{m(\sqrt B+6)^2}{(x+3)^4},\qquad m=x(|1-x|+2).
\]
Set $P=(x+3)^4-m(B+36)$ and $Q=(P^2-144m^2B)/(x+3)^4$. Direct expansion gives
\[
\begin{array}{c|cc}
 &P&Q\\ \hline
 0<x\le1&9(x^3+15x^2-9x+9)&9(5x-3)^2\\
 x=1+t,\ 0\le t<2&2t^4+27t^3+66t^2+104t+144&4t^4+44t^3+49t^2-36t+36
\end{array}
\]
Thus $P>0$, and $Q>0$ except at $w$. This proves $g<1$ off $w$. By continuity of the integrands the strict bound persists locally for complex $x$, also for the shifted indices below with a fixed prefactor. All moment sums may therefore be differentiated locally.

\sub{An eighteen-dimensional system}
Write $r=x/[B(x+3)^4]$, $U_n(b,c)=(T_n,T_{n-1})^t$, $T_{-1}=0$. Put $\Delta=b^2-4c$, $\ell=\T c/(2c)$ and $e=\T b-b\ell$. Coefficient comparison in $(1-2bz+\Delta z^2)^{-1/2}$ and differentiation with respect to the parameters give
\[
 (n+1)U_{n+1}=
 \begin{pmatrix}(2n+1)b&-n\Delta\\ n+1&0\end{pmatrix}U_n,\quad
 \T U_n=\begin{pmatrix}n\ell&ne\\-ne/\Delta&(n-1)\ell+(2n-1)be/\Delta\end{pmatrix}U_n.
\]
Use the three coordinates $(u^2,uv,v^2)^t$ for the symmetric square of $(u,v)^t$. Define
\[
 v_n=r^n U_n(1-x,1)\otimes\operatorname{Sym}^2 U_n(B,9B),\quad
 Y_i=\sum_{n\ge0} n^i v_n,\qquad Y=(Y_0^t,Y_1^t,Y_2^t)^t .
\]
The product rule and tensor multiplication define rational matrices by
\[
 \T v_n=(L_0+nL_1)v_n,\qquad
 (n+1)^3v_{n+1}=\sum_{i=0}^3 n^i R_i v_n .
\]
Here the second equation includes one factor $r$ in each $R_i$. Sum it to obtain $Y_3=(I-R_3)^{-1}\sum_{i<3}R_iY_i$, since $R_3(0)=0$. Substitution into $\T Y_i=L_0Y_i+L_1Y_{i+1}$ gives $\T Y=\mathcal M Y$ over $\Q(x)$. The identities initially hold off matrix poles.

\sub{The residuals}
The first coordinates of $Y_0,Y_1$ are $F,J$. Differentiating a row $uY$ amounts to applying $\nabla u=\T u+u\mathcal M$. Construct the following two rows by this rule, using $D=(X/\T X)\T$ and $\T\log\rho=\T(\rho^2)/(2\rho^2)$
\[
 R_F=\frac{648(x-3)(x+1)(x+3)^4}{x}\,\rho\LL(F/\rho),\qquad
 R_J=\frac Cx (J-\alpha F-\beta\T F).
\]

\section{The change of branch at \texorpdfstring{$w$}{w}}\label{sec:7}
\sub{Exact certificates for the residuals}
For each of the two polynomial rows $u$ from Section 6, the certificate consists of polynomials $P_i\in\mathbb Z[x]$ such that $\sum_{i=0}^m P_i\nabla^i u=0$ in all 18 coordinates. Thus $\mathcal P_m=\sum_{i=0}^m P_i(x)\T^i$ annihilates the corresponding residual. The coefficients multiply on the left. The following data are checked by \texttt{operators.py}.
\begin{center}
\begin{tabular}{@{}lrrcl@{}}
\toprule
Residual & $m$ & $\max\deg P_i$ & $P_m(w)$ & $\sum_iP_i(0)t^i$ up to scale\\
\midrule
$R_F$ &4&27&$\ne0$&$t(t-1)(t-2)(t-3)$\\
$R_J$ &6&37&$\ne0$&$t^2(t-1)^2(t-2)(t-3)$\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the certificates, append the rows of the identity matrix to $u,\nabla u,\ldots,\nabla^m u$, eliminate over $\Q(x)$ in the first 18 columns and clear denominators in the resulting relation. Divide by the common polynomial factor. The script then substitutes the coefficients back into the original rows. It also checks
\[
 \mathcal P_6\bigl[\poly\bigr]=0 . \tag{1}
\]
Through degree three only $n\le3$ contributes to $Y$. Direct substitution gives both residuals $O(x^4)$, with $F=1+x/3+2x^2/27-2x^3/81+O(x^4)$ and $J=x/3+x^2+106x^3/81+O(x^4)$. A nonzero leading term of degree $k\ge4$ would give an indicial root $k$. Consequently both residuals vanish near zero, hence on $(0,w)$. The normalization then gives $F=\rho Z(X)$ there.

\sub{The only singular corner}
Near $w$, set $h=x-w$, $\delta=-\log g$. Direct expansion gives
\[
 \delta=h^2 b_0(h),\qquad b_0(0)=3125/2304 .
\]
With three independent uniform angles $t_i\in[0,\pi]$, the product integral for $a_n$ is the expectation of the $n$th power of $e^{-\delta}\prod_i p_i$, where
\[
 p_i=1-\frac{\sin^2(t_i/2)}{\lambda_i},\qquad
 \lambda_1=\frac{3-x}4,\quad \lambda_2=\lambda_3=\frac{\sqrt B+6}{12},\quad K=\lambda_1\lambda_2\lambda_3 .
\]
All $\lambda_i>1/2$ nearby. The only point with $|\prod_i p_i|=1$ is the origin. Treat $\delta$ temporarily as an independent variable $s$. For $s>0$ the two sums are the integral of $(1-e^{-s}\prod_i p_i)^{-1}$ and its negative partial derivative in $s$, respectively.

Near the origin put $u_i=-\log p_i$. Each variable has density
\[
 \frac{\sqrt{\lambda_i}}{\pi\sqrt{u_i}}\,H_{\lambda_i}(u_i),\qquad
 H_\lambda(u)=e^{-u}\sqrt{\frac{u}{1-e^{-u}}}
                \bigl(1-\lambda(1-e^{-u})\bigr)^{-1/2}.
\]

\section{Computing the correction to the moment}\label{sec:8}
For $t=u_1+u_2+u_3$ sufficiently small, the Dirichlet integral gives the density
\[
 \frac{2\sqrt K}{\pi^2}t^{1/2}D_*(t,x),\qquad D_*=\sum_{k\ge0}d_k(x)t^k,\qquad
 d_k=\frac{\displaystyle\sum_{j_1+j_2+j_3=k}
 \prod_{i=1}^3\left((\tfrac12)_{j_i}[u^{j_i}]H_{\lambda_i}(u)\right)}
 {(\tfrac32)_k}.
\]
Indeed, substitute $u_i=t z_i$ on the unit simplex and integrate the convergent Taylor series term by term. In particular $d_0=1$.

Fix a small $\epsilon>0$. The integral outside $t<\epsilon$ is analytic in $(s,x)$ near $(0,w)$. To see this with the moving boundary, use polar coordinates in the original angle cube at its corner. Along every unit direction in the positive octant, $t$ has a positive quadratic leading term, bounded away from zero uniformly in direction. The radius where $t=\epsilon$ thus depends analytically on $x$, uniformly by compactness. Rescale the remaining radial interval to $[0,1]$. The denominator stays uniformly away from zero there, so the resulting integral is analytic.

Inside the corner, subtract $1/(s+t)$ from $1/(1-e^{-s-t})$. The difference is analytic. In the remaining term subtract $D_*(-s,x)$ from $D_*(t,x)$ to cancel $s+t$. The elementary integral is
\[
 \int_0^\epsilon\frac{\sqrt t}{t+s}\,\dd t
 =2\sqrt\epsilon-2\sqrt s\arctan\sqrt{\epsilon/s}
 =2\sqrt\epsilon+2\sqrt s\arctan\sqrt{s/\epsilon}-\pi\sqrt s .
\]
Only the last term is nonanalytic at zero. The singular part of $F$ is $-2\sqrt{Ks}\,D_*(-s,x)/\pi$. For $J$ apply $-\partial_s$ first, then set $s=\delta$. The square root equals $h\sqrt{b_0(h)}$ on the right and its negative on the left. Subtracting the continued left germ from the right germ gives
\[
 \pi\Delta F=-4\sqrt{K\delta}\,D_*(-\delta,x),\qquad
 \pi\Delta J=\frac{2\sqrt K}{\sqrt\delta}\sum_{k\ge0}(1+2k)d_k(-\delta)^k .
\]
At $w$ the corner integrals behave as $t^{-1/2}$ for $F$ and $t^{-3/2}$ for $J$ with positive leading constants. The integrands away from the corner give absolutely summable contributions. This proves convergence and continuity of $F$ at $w$ and divergence of $J$ there. The leading singular term in $J$ is $\sqrt{K(w)/b_0(0)}/(\pi |h|)$, giving the limit in §5. Set
\[
 A=-4\sqrt{K(w)b_0(0)}=-15\sqrt3/8,\qquad
 f=\pi\Delta F/A,\quad j=h\pi\Delta J/A .
\]
\sub{Finite verification at an ordinary point}
Since $\delta=O(h^2)$, only $d_0,d_1,d_2$ enter $f$ through degree six and $j$ through degree five. Expansion over $\Q$ in \texttt{jets.py} gives $f=h-475h^2/576+O(h^3)$, $j=-1152/3125+O(h)$ and
\[
 \LL(f/\rho)=O(h^4),\qquad
 C\left(j/h-\alpha f-\beta\T f\right)=-\frac{64}{15}x\poly+O(h^6).
\]
The left residuals vanish. The right residuals extend analytically to $w$, since $C$ cancels the pole. Their scalar equations hold there by continuation, and $w^mP_m(w)\ne0$ in both. Uniqueness, (1) and $-64A/15=8\sqrt3$ give
\[
 R_F=0,\qquad R_J=\frac{8\sqrt3}{\pi}\poly .
\]
Analyticity extends these identities throughout $(w,3)$. This proves the formula for $J$. By §4, the identity for $R$ extends across $3$ to $+\infty$ and on the left through zero to $l_1$. This completes VIII-6 in Theorem 1.

\section{The level-six solutions}\label{sec:9}
Use $q=e^{2\pi\ii\tau}$, $\T_q=q\,\dd/\dd q$, and $\eta_j=\eta(j\tau)$ for the Dedekind eta function. Set
\[
 a=\left(\frac{\eta_1\eta_2}{\eta_3\eta_6}\right)^4,\qquad
 A_6=a+14+81/a,\qquad M=1/A_6,\quad E=\T_q\log M,\quad
 \Z=E/\sqrt{G(M)} .
\]
We recall the level-six argument of \cite[§§6.1--6.5]{SL}. The modular data are also given by Campbell, Cooper and Ye \cite[Tables 2, 4 and 14, Theorem 2.1]{CCY}, building on \cite[Theorem 2.2]{HSY}. We specify the checks so the two CM points needed for (N16) and the extra one for the quadratic point can be verified separately.

\sub{The modular parameter}
The eta quotient criterion \cite{Ono} gives invariance of $a$ under $\Gamma_0(6)$, since the two exponent sums weighted by $j$ and $6/j$ are $-24,24$ and the product of the $j$ to their exponents is $(1/81)^2$. The eta transformation law gives $a(-1/(6\tau))=81/a(\tau)$. Under $W_2=\left(\begin{smallmatrix}2&-1\\6&-2\end{smallmatrix}\right)$ the eta arguments exchange $1,2$ and $3,6$ up to the usual linear factors, so $a\circ W_2$ is a constant times $a$. Evaluation at the fixed point $(2+\ii\sqrt2)/6$ gives constant $1$.

The full Atkin--Lehner extension $\Gamma_0(6)^+$ has one cusp and contains $\Gamma_0(6)$ with index four, by the squarefree-level cusp and involution formulas \cite{AL,SL}. Thus $A_6$, holomorphic on the upper half-plane and with expansion $q^{-1}+10+O(q)$, has degree one on the compact quotient. Its degree on $X_0(6)$ is four. On $\tau=\ii y$,
\[
 a=q^{-1}\prod_{j\ge1}\big[(1+q^j+q^{2j})(1+q^{2j}+q^{4j})\big]^{-4}
\]
is strictly increasing with $y$ and equals $9$ at $y=1/\sqrt6$. Thus $M(\ii y)$ decreases from $1/32$ to $0$ as $y$ increases from $1/\sqrt6$ to infinity. Its derivative never vanishes in this open interval. The map $x\mapsto X$ increases from $0$ to $1/32$ on $(0,3)$.

\sub{The differential equation}
The weight-two transformation law for $E$ makes $S=(2E\T_q^2 E-3(\T_q E)^2)/E^4$ invariant. At a finite nonzero value of $M$ with elliptic order $e$, $E$ vanishes to order $e-1$ upstairs. Thus $S$ has pole order at most two downstairs. It is regular at the cusp and at poles of $M$, where $E$ has a simple pole. The area formula gives at most three elliptic points since the area is $\pi$, the genus is zero and there is one cusp. The rational function on the right below has at most four poles counted with multiplicity. The exact check through $q^{63}$ in \texttt{modular6.py} therefore proves
\[
 S=\frac{H+D^2 G}{G}-\frac{3(DG)^2}{4G^2}\quad(X=M).
\]
Substitution yields $2\Z\T_q^2\Z-3(\T_q\Z)^2=H\Z^4$. For $\partial=\sqrt G D$ one has $\T_q=\Z\partial$ and $\partial^2\sqrt{\Z}=H\sqrt{\Z}/4$. The square $V$ of any solution of this last equation satisfies $\partial^3 V-H\partial V-(\partial H)V/2=0$, or $\LL V=0$. Hence $\Z=Z$ by normalization. Moreover
\[
 D y=-1/(2\pi Z\sqrt G),\qquad \partial y=-1/(2\pi Z).
\]
It follows by differentiation that $y\sqrt Z$ is another solution of the second-order equation. In particular both $Z$ and $y^2 Z$ solve $\LL V=0$.

\section{Three CM points and the matching argument}\label{sec:10}
For $N=2,3,5$ put $\tau_N=\ii y_N=\ii\sqrt{N/6}$ and $X_N=M(\tau_N)$. These classical data occur in \cite[Table 14]{CCY}. The following independent verification uses symmetric polynomials $\Phi_N(U,V)$ of degree $d$ in each variable, supplied in \texttt{modular6.json}.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$N$&$d$&pole bound $b$&precision $K_q$&$X_N$&$\kappa_2$&$\lambda_N$\\
\midrule
2&4&64&77&$1/50$&$-100/27$&$2/9$\\
3&6&144&169&$1/96$&$1368/25$&$1/5$\\
5&6&288&325&$1/320$&$20320/81$&$1/6$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, let $U=M(\tau)$ and $V=M(N\tau)$. The meromorphic function $(UV)^{-d}\Phi_N(U,V)$ is a polynomial in $A_6(\tau),A_6(N\tau)$ on $X_0(6N)$. These two functions have the same degree by the Fricke involution at $6N$. Each degree is $4\psi(6N)/\psi(6)$, where $\psi(n)=n\prod_{p\mid n}(1+1/p)$. Hence $b=8d\psi(6N)/\psi(6)$ bounds the pole divisor. The check $\Phi_N(U,V)=O(q^{K_q})$, $K_q=b+d(N+1)+1$, forces the function to vanish identically.

Replacing $\tau$ by $\tau/N$ and using Fricke at level six gives a relation between $M(\tau)$ and $M(-N/(6\tau))$. At $\tau_N$ the arguments coincide. The diagonal polynomials in order $N=2,3,5$ are
\[
\begin{aligned}
 &2U^3(4U+1)^2(5U-1)^2(50U-1),\\
 &3U^4(16U-1)^2(16U+1)^3(96U-1),\\
 &U^2(5U-1)(16U-1)(16U+1)^2(32U-1)^2(49U+1)(112U+1)^2(320U-1).
\end{aligned}
\]
Each has just one root in $(0,1/32)$, simple. By symmetry the local second coordinate has expansion $X_N-z+\kappa_2z^2+O(z^3)$ for first coordinate $X_N+z$. At the diagonal root
\[
 \kappa_2=-\frac{\Phi_{UU}-\Phi_{UV}}{\Phi_U},\qquad
 \lambda_N=1+\frac{DG}{2G}-X_N\kappa_2 .
\]
Twice differentiating $M(-N/(6\tau))$ as a function of $M(\tau)$ gives $M''/M'-\kappa_2 M'=\ii/y_N$ at $\tau_N$. Substituting $M'=2\pi\ii M Z\sqrt G$ gives
\[
 (D+\lambda_N)Z(X_N)=1/(2\pi y_N\sqrt{G(X_N)}). \tag{2}
\]
\sub{Determining the right branch of $F$}
At $x=w$ one has $X=X_5$, $G=729/800$, $X'/X=45/16$ and $DG/(2G)=-4/81$. The functions $W=\Delta F/\rho$ and $V=Z(y^2-5/6)$ both solve $\LL$ and vanish there. The expansion of $f$ in Section 8, (2) and $D y=-1/(2\pi Z\sqrt G)$ give
\[
 DW=\frac{A}{\pi\rho(w)(45/16)}=-\frac{y_5}{\pi\sqrt G}=DV,\qquad
 \frac{D^2W}{DW}=-\frac{19}{162}=-\lambda_5-\frac{DG}{2G}=\frac{D^2V}{DV}.
\]
Indeed $D^2V/DV=DZ/Z+Dy/y-DG/(2G)$ there, and the first two terms sum to $-\lambda_5$ by (2). The third-order equation is ordinary at $X_5$. Thus $W=V$, so $F/\rho=Z+V$ on the right. This proves Theorem 2.

\section{Evaluations on the right of \texorpdfstring{$w$}{w}}\label{sec:11}
Put $c=\alpha+\beta\T\log\rho$ and $d=\beta\T\log X$. For $x$ on the right with $X=X_N$, choose a linear weight $u+vn$ with $u+vc=vd\lambda_N$. Since $D y=-1/(2\pi Z\sqrt G)$, (2) gives
\[
 \pi(uF+vJ)=vd\rho\,\frac{1/6-y_N^2}{2y_N\sqrt G}+vK_1(x). \tag{3}
\]
The sign in the numerator follows by differentiating $y^2$ in $Z(1/6+y^2)$.

\sub{The rational point $x=9/7$}
Here $X=1/96$, $N=3$, $y_3^2=1/2$ and $\lambda_3=1/5$. Substitution gives
\[
 \rho=\frac{25\sqrt6}{42},\qquad \sqrt G=\frac56,\qquad
 c=-\frac{191}{420},\qquad d=-\frac{37}{42},\qquad K_1=\frac{65\sqrt3}{147}.
\]
Thus $u=39$, $v=140$ work. The two terms in (3) give respectively
\[
 \pi(39F+140J)=\frac{1850\sqrt3}{63}+\frac{1300\sqrt3}{21}=\frac{5750\sqrt3}{63}.
\]
Since $B=864/49$, scaling the two parameter pairs by $7$ and $49/36$ via $T_n(kb,k^2c)=k^nT_n(b,c)$ gives $(-2,49)$ and $(24,294)$, with base $60000$. Finally $T_n(-2,49)=(-1)^nT_n(2,49)$. This proves (N16) and Corollary~\ref{main:B}.

\sub{The quadratic point over $X=1/50$}
Let $s=\sqrt6$ and $x_* =3(1+s)/5$. Here $N=2$, $\lambda_2=2/9$, $y_2^2=1/3$, and
\[
 \rho=\frac{9(\sqrt2+2\sqrt3)}{25},\quad \sqrt G=\frac{9\sqrt3}{25},\]\[
 (c,d,K_1)=\frac{1}{2875}\bigl(-949+11s,-168-198s,488\sqrt3+904\sqrt2\bigr).
\]
Using $u=547-33s$, $v=1725$ in (3) gives the following consequence.
\call{\[
 \sum_{n\ge0}(1725n+547-33\sqrt6)\,a_n\!\left(\frac{3+3\sqrt6}{5}\right)
   =\frac{27(61\sqrt3+113\sqrt2)}{5\pi}.
\]}
\sub{The endpoint $x=3$}
The second expression for $a_n$ in §6 is polynomial in $B$ apart from the prefactor in $x$, since the square removes the parity of $\sqrt B$. The majorant has limit $1/3$, so $F,J$ extend analytically and $\T F$ stays bounded. Here $\beta=0$, $\alpha=-1/4$, $K_1=\sqrt3/2$. Only even indices survive as $T_{2m}(0,9)=9^m\binom{2m}{m}$. Using $T_{2m}(-2,1)=\binom{4m}{2m}$ gives the classical identity
\[
 F(3)+4J(3)=\sum_{m\ge0}(8m+1)\frac{(4m)!}{2304^m(m!)^4}=\frac{2\sqrt3}{\pi}.
\]

\section{The six remaining scalar equations}\label{sec:12}
Return to the notation of §§2--4. Each remaining line has one central binomial factor and two trinomial factors. Write its base as $z$ and the remaining pairs as $(b_j,c_j)$, $j=1,2$. On IX-6 we can equivalently use $b_j=1$, $c_j=\beta_j^{-2}$ and $z=\beta_1\beta_2/(\beta_1+\beta_2)^2$. In the notation of §6 set
\[
 v_n=\binom{2n}n z^n U_n(b_1,c_1)\otimes U_n(b_2,c_2).
\]
For identical factors merge the two middle entries, adding the corresponding columns when applying a matrix. The resulting size $s$ is three for VII and four for IX.
\sub{From the recurrence to a scalar equation}
Let $B_j(n),D_j(n)$ be the two matrices in the recurrence and differentiation formulas of §6, respectively. Before merging, set
\begin{align*}
 \sum_{i=0}^3 n^i A_i&=2(2n+1)z\, B_1(n)\otimes B_2(n),\\
 L_0+nL_1&=D_1(n)\otimes I+I\otimes D_2(n)+n(\theta z/z)I .
\end{align*}
Thus $(n+1)^3v_{n+1}=\sum_i n^i A_i v_n$ and $\theta v_n=(L_0+nL_1)v_n$. With $Y_j=\sum_n n^j v_n$, the equations
\[
 Y_3=(I-A_3)^{-1}\sum_{i<3}A_iY_i,\qquad
 \theta Y_i=L_0Y_i+L_1Y_{i+1},\quad i=0,1,2,
\]
give $\theta Y=MY$ for the stack of the first three moments. We work over $\Q(x)$. The inversions in \texttt{system.py} check nonsingularity over that field. These identities hold at regular strict points by summation. A common denominator can be cleared before taking limits.

For the four lines with a second component let $q$ denote a local square root of the rational function $Q^2$ obtained by squaring the corresponding formula of §3, even when working near zero. In the two other cases set $q=1$. Thus $q$ is a normalizing function, distinct from the piecewise choice in the theorem. Let $R=J-\alpha F-\beta\theta F=r_0Y$. Recursively form
\[
 r_{j+1}=\theta r_j+r_jM-\frac{\theta(q^2)}{2q^2}r_j .
\]
Then $\theta^j(R/q)=r_jY/q$. Gaussian elimination on the rows gives polynomials $P_j$ for which
\[
 \sum_{j=0}^k P_jr_j=0,\qquad
 \sum_{j=0}^k P_j\theta^j(R/q)=0.
\]
The script \texttt{ode.py} checks the first equality on the original rows in all $3s$ coordinates. For the four nonzero candidates $P_0=0$, so every constant is a solution.

\section{Initial conditions and the gap on IX-6}\label{sec:13}
\begin{center}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{lrrll}\toprule
Line & $k$ & $\deg P_k$ & Indicial polynomial up to scale & Ordinary point\\\midrule
VII-14a & 3 & 15 & $t^2(t-1)$ & ---\\
VII-14b & 3 & 19 & $t^2(t-1)$ & $1$\\
VII-2a & 3 & 8 & $t^2(t-1)$ & $w_a$\\
VII-2b & 3 & 19 & $t^2(t-1)$ & $w_b$\\
VII-34 & 3 & 30 & $t^2(t-1)$ & ---\\
IX-6 & 5 & 101 & $t^2(t-1)(t+1)^2$ & $w_c=(\sqrt3-1)/4$\\\bottomrule
\end{tabular}\end{center}
Direct substitution of $n=0,1,2$ gives $R=O(x^3)$ in all six cases. The order of $q$ at zero is zero or one, so $R/q=O(x^2)$. A nonzero leading term would give an integer root $\ge2$ of $\sum P_j(0)t^j$. This proves $R=0$ on each initial component and finishes VII-14a and VII-34. For each point $w$ in the last column, reduction modulo its minimal polynomial gives $P_k(w)\ne0$. Thus $k$ Taylor coefficients suffice once the right germ of $R/q$ extends to $w$.
\sub{An integral through a gap}
Recall $D,W,P$ from §§3--4. For $x>0$ we have $W>0$ since $16x^4-3x^2+1>0$. At $t_0=0$ the values of $W^2(1-P)/D^2$ at the four pairs of signs for the remaining cosines are
\[
\begin{array}{ll}
 ++:\ (8x^2+4x-1)^2,&+-:\ (2x+1)^2(4x^2+2x+1)^2,\\
 -+:\ (16x^2-4x+1)^2,&--:\ (4x+1)^2(16x^3+1).
\end{array}
\]
Only the first vanishes at a positive point, $w_c$. By multilinearity this is the unique singular corner. Even when $P<-1$ somewhere, the functions
\[
 F_*=\mathbb E(1-P)^{-1},\qquad J_*=\mathbb E P(1-P)^{-2}
\]
are real analytic for $x>0$, $x\ne w_c$. They agree with the sums wherever $\varkappa<1$. By identity of analytic functions the left relation holds up to $w_c$.

To justify the system to the right, insert a factor $t^n$ in every moment. For shifted indices start at $n=1$, extracting one factor from each unshifted power. The remaining sums are weighted geometric series with denominator a power of $1-tP$. For fixed regular $x\ne w_c$, continue from $t=0$ to $1$, locally uniformly in $x$. The system with $z$ replaced by $tz$ therefore holds at $t=1$ after clearing denominators. This justifies applying §12 to the integral. Once matched, its right identity reaches $(f,g)$ by real analyticity. No ordinary sum is assigned to the divergent series in the gap.

\section{A second local argument}\label{sec:14}
For VII-2a, VII-2b and IX-6 take $w=w_a,w_b,w_c$ respectively. In the last case use the starred integrals of §13. Near the exceptional corner write
\[
 P=g\prod_{i=1}^3p_i,\quad p_i=1-\sin^2(t_i/2)/\lambda_i,\qquad
 g=P(0,0,0),\quad K=\lambda_1\lambda_2\lambda_3.
\]
Use $\lambda=1$ for the central factor and $(b+2r)/(4r)$ for a factor $b+2r\cos t$. For IX take the two factors $U+2xD^2\cos t_1$ and $V+2D^2\cos t_2$ of §4. In the normalized pair with $b=1$ this means a negative square root for the second factor because $V(w_c)<0$. Each $\lambda_i$ is positive. For the two VII cases the center and the chosen root of each factor are positive, making the maximum unique. For IX the corner assertion follows from §13.

Set $h=x-w$, $s=1/g-1=h^2B(h)$ with $B(0)>0$, as verified by the local expansions in §15. Initially regard $s$ as independent of $x$. With $t=1-\prod p_i$ the integrands for $F,J$ are $(1+s)/(s+t)$ and its image under $-(1+s)\partial_s$.
\sub{A triangular substitution}
In the corner put $v_i=(1-p_i)\prod_{j<i}p_j$. Then $t=\sum v_i$ and the preceding product is $1-\sum_{j<i}v_j$. The arcsine density of $\sin^2(t_i/2)$ and the triangular Jacobian give the joint density
\[
 \frac{\sqrt K}{\pi^3}\prod_{i=1}^3
 \frac{\dd v_i}{\sqrt{v_i}\sqrt{1-\sum_{j<i}v_j-\lambda_i v_i}} .
\]
The entire simplex occurs for small positive $t$. Substituting $v_i=tz_i$ gives the density
\[
 \frac{2\sqrt K}{\pi^2}\sqrt t\,D_*(t,x),\qquad
 D_*=\mathbb E_z\prod_{i=1}^3(1-tL_i)^{-1/2},\quad
 L_i=\sum_{j<i}z_j+\lambda_i z_i
\]
where the expectation is Dirichlet with all parameters $1/2$. Here $D_*$ refers to the current substitution. Outside the corner the denominator is separated from zero. The radial argument of §8 applies, since the quadratic part of $t$ is $\sum_i t_i^2/(4\lambda_i)$.
\sub{The signed difference}
Replacing $D_*(t,x)$ by $D_*(-s,x)$ changes only the analytic part, as in §8. With $\sqrt s=|h|\sqrt B$, subtract the continued left germ from the right germ. For $h>0$,
\[
 \Delta F=-\frac4\pi\sqrt K(1+s)\sqrt s\,D_*(-s,x),\qquad
 \Delta J=-(1+s)\partial_s\Delta F.
\]
Apply $\partial_s$ before setting $s=h^2B$. Apply $\theta$ to $\Delta F$ after this substitution.

\section{Exact local matching}\label{sec:15}
Since the left relation continues meromorphically as a relation of germs, the right value is $R=\Delta J-\alpha\Delta F-\beta\theta\Delta F$. Both $h\alpha$ and $h\beta$ are regular. It follows that $hR$ has an analytic right germ at zero. Choose $q=Q>0$ on the right, using the same algebraic expression near $w_c$ for IX. Then $hq$ has a nonzero analytic limit.
\sub{A finite calculation in three quadratic fields}
Write $D_*=\sum d_j(x)t^j$. Up to order four in $h$ only the following coefficients contribute.
\[
 d_0=1,\quad d_1=\tfrac12\sum_i\mathbb E L_i,\quad
 d_2=\tfrac38\sum_i\mathbb E L_i^2+\tfrac14\sum_{i<j}\mathbb E L_iL_j.
\]
Here $\mathbb E z_i=1/3$ and $\mathbb E z_i z_j=(1+2\delta_{ij})/15$. Put
\[
 D_2^*=\sum_{j=0}^2d_j(-s)^j,\quad T_2^*=\sum_{j=0}^2(2j+1)d_j(-s)^j,\quad
 P_*=K(w)B(0),\quad A=(1+s)\sqrt{KB/P_*}.
\]
Define
\[
 u=hAD_2^*,\qquad v=-A\left(h^2D_2^*+\frac{(1+s)T_2^*}{2B}\right),\qquad
 E=v-h\alpha u-h\beta x\,\frac{\dd u}{\dd h}.
\]
Then $\pi hR=-4\sqrt{P_*}E+O(h^6)$. Indeed the first omitted term in $\Delta F$ has order seven. The factor $h$ in $h\Delta J$ leaves the error there of order six.

The calculation in \texttt{lines/jets.py} uses truncated power series over $\Q(\sqrt d)$, $d=2,17,3$. It checks that $s$ has a double zero, $B(0)>0$, and $16P_*E^2-h^2q^2=O(h^k)$. To make the sign check explicit, the initial values are
\[
\begin{array}{c|c|c}
 &-E(0)&k\\\hline
{\rm VII\!-\!2a}&(335+254\sqrt2)/16807&3\\
{\rm VII\!-\!2b}&197/3723408+\sqrt{17}/73008&3\\
{\rm IX\!-\!6}&19/16224+\sqrt3/2028&5
\end{array}
\]
All three are positive. Thus $R/q=1/\pi+O(h^k)$. The ordinary-point test in §13 gives the claimed equality, first locally and then by analyticity on the whole right component.
\sub{Independent check for VIII-6}
With the three $\lambda_i$ of §7, the same triangular calculation yields $K(w)=243/500$ and $B(0)=3125/2304$. The script \texttt{lines/viii/local.py} verifies the normalized moment difference through degree seven using the additional cubic density coefficient. This checks the logarithmic calculation by a different change of variables.

\section{The separated interval of VII-14b}\label{sec:16}
The second interval starts at $1/2$, where both trinomial factors degenerate. We instead use the ordinary point $x=1$ and the value obtained in §11. This step uses no modular continuation on VII-14b.

Set $h=x-1$ and use $u,z$ of §2. Write
\[
 v=zu=-\frac{x^3(2x-1)^2}{(2x+1)(5x^2-1)^2},\qquad
 v(1)=-1/48,\quad z=O(h^2),\qquad C_m=\frac{(4m)!}{2304^m(m!)^4}.
\]
For $E_m=a_{2m}/C_m$, $O_m=a_{2m+1}/C_m$, one has
\[
 E_m=(-48v)^{2m}(1+m^2/u)+O(h^4),\qquad
 O_m=(-48v)^{2m}2(4m+1)(2m+1)z+O(h^4).
\]
In fact $T_n(1,u)=\sum_j n!u^j/((n-2j)!(j!)^2)$. The two largest powers for $n=2m$ and the largest for $n=2m+1$ give the displayed terms after squaring and inserting the central binomial coefficient. At $x=1$ we have $\varkappa=1/3$, so Taylor coefficients can be summed term by term.

For each $m$ the contribution to $R$ divided by $C_m$ equals
\[
 (2m-\alpha)(E_m+O_m)+O_m-\beta(1+h)(E_m+O_m)'.
\]
Expansion by \texttt{point.py} gives
\[
 \frac{3(8m+1)}{28}
 -\frac{h^2}{1344}\left(\frac{T(m)}2+3(8m+1)\right)+O(h^3)
\]
where $T(m)=2304m^3-8(2m+1)(4m+1)(4m+3)$. Since
\[
 C_m T(m)=2304\big(m^3 C_m-(m+1)^3 C_{m+1}\big),
\]
the sum of this part vanishes by telescoping. The remaining terms give
\[
 R=\frac{2\sqrt3}{\pi}\left(\frac3{28}-\frac{h^2}{448}\right)+O(h^3).
\]
The expansion of $Q_{\rm VII-14b}$ in §3 agrees with $\pi R$ through degree two, including the positive sign. Since $x=1$ is ordinary for the third-order equation, $R=Q/\pi$ on $(1/2,c)$. Together with §§4--15 this proves Theorem 1 and Theorem~\ref{main:A}.
\sub{Logical dependencies}
The initial-interval calculation uses the indicial polynomials only. The right branch of VIII-6 fixes the value with base 2304. This in turn supplies the only external value used in the present step. The shorter arguments below may also start from the classical tables, without using this dependency.

\section{A first-order equation on each type VII curve}\label{sec:17}
This section and §18 give a second proof for the three nonzero corrections of type VII. The calculation uses the system of van Hoeij, van Straten and Zudilin \cite[§2]{vHvSZ25} in the coordinates of \cite[Lemma 6.2]{MPVII}. Zudilin's satellite relation \cite[Theorem 2]{Zud14} and the row calculation of \cite[Proposition 6.4]{MPVII} are precedents. See also \cite[Remark 3.3]{CWZ} for the discovery of satellite identities.
\sub{Restriction to a curve}
Write $a_n=\binom{2n}n z^n T_n(b,c)^2$ and set
\[
 u=c/b^2,\quad Z=zb^2,\quad t=u/(1-4u),\qquad r=Z(1-4u).
\]
The generating function of $T_n$ gives $F=H(t,r)=\sum_n\binom{2n}n P_n(\sqrt{1+4t})^2r^n$, with $P_n$ the Legendre polynomial. For $N=r\partial_r$ and $K=t\partial_t$ the cited equations read
\begin{align*}
(1-4r)N^2H&=2rH+6rNH+2rKH+(1+4r)NKH,\\
2(1+4t)K^2H&=4tNH-2(2t+r)KH+(1+8t-4r)NKH.
\end{align*}
They hold also on the second component. Indeed each coefficient identity in $r$ is polynomial in $t$, and at regular strict points the sums converge normally in a neighborhood in both variables.
\sub{The row calculation}
Set $A=r'/r$, $B=t'/t$ and $G=(H,NH,KH,NKH)^t$. Then $J=NH$ and
\[
 R=\nu G,\qquad \nu=(-\alpha,1-\beta xA,-\beta xB,0).
\]
Let $p,s$ be the rows expressing $N^2H,K^2H$ above, after division by the respective prefactors. If $\nu=(a,b_0,c_0,0)$, the product rule gives $R'=\eta G$ where
\[
 \eta=(a',b_0'+Aa,c_0'+Ba,Bb_0+Ac_0)+Ab_0p+Bc_0s.
\]
Substitution of the five curves into this explicit formula gives $\eta=m\nu$ with $m=\eta_1/\nu_1$ using the first coordinate. For VII-14b, VII-2a and VII-2b, \texttt{check.py} verifies all four coordinates and the additional rational equality
\[
 \boxed{\quad m=\frac{(Q^2)'}{2Q^2},\qquad (R/Q)'=0.\quad}
\]
On each second component $Q$ is positive and real analytic. Any apparent holes in these coordinates disappear by analyticity of $R/Q$. It remains to fix one constant on each of the three intervals.

\section{Fixing the constants by classical evaluations}\label{sec:18}
For the pairs $X,\lambda$ in the following table the positive formula of Campbell, Cooper and Ye \cite[Theorem 2.4, (2.13), Tables 4 and 7]{CCY}, in the tradition of \cite{CCL}, is
\[
 \sum_{m\ge0}\frac{(4m)!}{(m!)^4}(m+\lambda)X^m
 =\frac{1}{\pi\sqrt{2N(1-256X)}}.
\]
Let $v=zc$ and $Z=zb^2$ in the notation of §17. At the listed points $Z=0$ and $\beta Z'=0$. The polynomial $z^n T_n(b,c)^2$ is homogeneous in $Z,v$. Odd terms vanish at $Z=0$, while $a_{2m}=(4m)!v^{2m}/(m!)^4$. Terms in $Z'$ disappear from $\beta\theta F$ by the second condition. Thus
\[
 R=j\sum_{m\ge0}\frac{(4m)!}{(m!)^4}(m+\lambda)X^m,
 \qquad j=2-2\beta x v'/v,\quad X=v^2,\quad\lambda=-\alpha/j.
\]
\begin{center}\small\renewcommand{\arraystretch}{1.55}
\begin{tabular}{@{}lccccc@{}}\toprule
Line & $x$ & $1/X$ & $j$ & $\lambda$ & $N$\\\midrule
VII-14b & $1$ & $2304$ & $6/7$ & $1/8$ & 3\\
VII-14b & $(1+2\sqrt2)/7$ & $256(11+8\sqrt2)^2$ & $2$ & $(9-3\sqrt2)/56$ & 7\\
VII-2a & $2$ & $2304$ & $3/2$ & $1/8$ & 3\\
VII-2b & $1/6$ & $20736$ & $10/9$ & $1/10$ & 5\\
VII-2b & $1/4$ & $614656$ & $2$ & $3/40$ & 9\\\bottomrule
\end{tabular}\end{center}
Direct substitution, checked in \texttt{check.py}, gives $j>0$ and $Q^2=j^2/[2N(1-256X)]$. Hence the constant $R/Q$ is $1/\pi$ on all three second components. For $N=3,5,9$ the formulas go back to Ramanujan \cite[(40)--(42)]{Ram}. The $N=7$ case is a known quadratic irrational evaluation.
\sub{One more specialization}
At $x=2+2\sqrt2$ on VII-2a we have $\beta=0$ and $T_n(-2\sqrt2,2)=(-\sqrt2)^n\binom{2n}n$. The result is the level-four series of \cite[Table 11, $N=2$]{CCY} with coefficients $\binom{2n}n^3$ and
\[
 X=(5\sqrt2-7)/8,\qquad \lambda=2/7-\sqrt2/14,\qquad
 Q^2=1/[2(1-64X)] .
\]
The six specializations therefore represent five distinct classical modular values. Their role here is to normalize or test identities on open intervals.

\section{Intersections with Sun's series}\label{sec:19}
Sun's type VII list appears in \cite{Sun14,SunList}. For each of the five VII curves and each of the seven listed points, we compare the rational parameters $(u,Z)$ of §17. For a target $(u_0,Z_0)$ the greatest common divisor of the numerators of $u-u_0$ and $Z-Z_0$ contains all regular matches. Of the 35 pairs only three give a nonconstant divisor. Substitution gives
\begin{center}\renewcommand{\arraystretch}{1.35}
\begin{tabular}{llll}\toprule
Line & Sun & Parameter & Component\\\midrule
VII-2a & VII1 & $8$ & second\\
VII-2a & VII2 & $2\pm4\sqrt2/3$ & both\\
VII-34 & VII7 & $1/4$ & initial\\\bottomrule
\end{tabular}\end{center}
The last case belongs to \cite{SL,MPVII}. The test concerns equality of normalized parameters. It does not exclude identities between differently parameterized sums.
\sub{The point $x=8$}
Here $(t,r)=(1/14,14/225)$. In the coordinates of §17, Zudilin's identity \cite[Theorem 2]{Zud14}, also \cite[(6.9)]{MPVII}, reads $\psi G=0$ with
\[
 \psi=(2t(3+4t),-(1-t)(3+5t),4(1+t)(1+4t),0).
\]
The correction row at this point satisfies
\[
 \nu(8)=\frac{(28,221,0,0)}{221}+\frac{28}{221}\psi.
\]
Since VII1 gives $28H+221NH=2700/(7\pi)$, the value $R(8)=2700/(1547\pi)$ already follows. None of the five curves satisfies $r=t/(1+t)^2$ identically. Nor does any lie on the whole locus $(1-4Z(1+36u))^2=2304uZ^2$ of \cite[Remark 7.1]{MPVII}.
\sub{Two branches give a proof of VII2}
At both $x_\pm=2\pm4\sqrt2/3$ we have $(u,Z)=(9/16,1/49)$. Now take the row $v=(-\alpha,1-\beta xZ'/Z,-\beta xu'/u)$ acting on $(F,J,u\partial_u F)^t$, with $u,Z$ independent. Put $\gamma=v_3(x_+)/v_3(x_-)$. Direct reduction in $\Q(\sqrt2)$ gives
\[
 v(x_+)-\gamma v(x_-)=\frac{1+2\sqrt2}{96}(5,24,0).
\]
Since $R(x_-)=0$ and $R(x_+)=Q(x_+)/\pi$, this proves the known evaluation
\[
 \sum_{n\ge0}\frac{24n+5}{784^n}\binom{2n}nT_n(4,9)^2
 =\frac{49(\sqrt3+\sqrt6)}{9\pi}.
\]
This derivation uses no input from VII2. For an earlier proof see \cite[Theorem A]{MPVII}.

\section{A later integral argument for VII-14a}\label{sec:20}
Hughes \cite[§4, Theorem 11]{Hughes} proves that the double angular integral of $Z_H^{-1/2}$ is even in $q$ for $r>0$, $a>2r$, $|q|<1/4$, where the cosines of the two angles are $u,v$ and
\[
 Z_H=4(a-rv+q(av-r))+
 \big((1-a)^2+(r+q)^2+2(r+q)(1-a)v\big)(1-u)/2 .
\]
His application is to IX1. The following substitution gives an alternative proof of the zero relation for VII-14a. Integrating out the central binomial factor yields $F=\mathbb E P^{-1/2}$ with
\[
 P=1-4z(1+x^2+2xu)(1+x^2+2xv),\qquad z=\frac{x}{(1+x)^3(1-3x+4x^2)}.
\]
Take
\[
 a=\frac{x^2-6x+1}{(1+x)^2},\qquad r=\frac{8x^2}{(1+x)^2},\qquad
 C=\frac{1+x}{4(4x^2-3x+1)} .
\]
Direct expansion gives $P=C Z_H|_{q=0}$. Let $S$ be the mean of $\partial_qZ_H|_0$ and the expression with $u,v$ interchanged. The second identity in \texttt{pencil.py} is
\[
 1-(1+2\alpha)P+\beta x\partial_xP
 =\frac{-4x^2(x+1)}{7(3x-1)(5x^2-2x+1)} S.
\]
Multiplying by $P^{-3/2}/2$ and averaging gives $R$ on the left, since the first moment has integrand $(1-P)P^{-3/2}/2$. On the right symmetry of $P$ permits either term of $S$, and evenness in $q$ gives zero. The hypotheses hold in a punctured neighborhood of zero. Analyticity gives the result on the full initial interval.
\sub{Limits of this comparison}
For a direct match with $C Z_H|_0$, the four corner values must satisfy $B_i C=(C+A_i/4)^2$, where $A_i$ are the values at $u=1$ and $B_i$ those at $u=-1$ with $v=\pm1$ fixed. Subtraction gives $C[16(B_1-B_2)-8(A_1-A_2)]=A_1^2-A_2^2$. Eliminating $C$ at $x=1/100$ rules out the corresponding algebraic identity for VII-14b, VII-2a, VII-2b and IX-6 under sign changes and exchange of angles. This leaves more general transformations open.

For IX-6 the two normalized parameters do not simultaneously match those of IX1 or IX2, even after permutation. The script compares their sum and product by polynomial gcd. Sun's formulations \cite{Sun23}, the proofs in \cite{MPIX,Hughes} and the corner method of \cite{Atlas} remain relevant precedents.

\setcounter{theorem}{2}\setcounter{equation}{3}
\section{Modular coordinates and CM weights}\label{sec:notation}
We now determine the unweighted solutions on three more intervals. We distinguish the pullback $R$ below from the residual of the preceding proofs, now denoted by $Q/\pi$. The normalization is that of \cite[Theorems A and B]{SL}. Write $\eta_j=\eta(j\tau)$ and
\[
 X_2=\frac{w}{(1+64w)^2},\quad w=(\eta_2/\eta_1)^{24},\qquad
 X_6=\frac1{a+81/a+14},\quad a=(\eta_1\eta_2/(\eta_3\eta_6))^4.
\]
Thus $X_6=M$ of Section~\ref{sec:9}. Write
\[
\begin{array}{c|cc}
\ell&G_\ell(T)&H_\ell(T)\\\hline
2&1-256T&48T\\
6&(1+4T)(1-32T)&8T+96T^2
\end{array}
\]
and $D_T=T\,\dd/\dd T$. The cusp normalization is
\[
 Z_\ell(X_\ell(\tau))=\frac{X_\ell'(\tau)}{2\pi\ii X_\ell(\tau)\sqrt{G_\ell(X_\ell(\tau))}},
 \qquad Z_\ell(0)=1 .
\]
The square root is positive on the upper imaginary ray $\tau=\ii y$, $y>1/\sqrt{\ell}$. We use the modular parametrizations and third-order equations of \cite{SL,CCY}. For level six Section~\ref{sec:9} gives a direct check. At level two the eta quotient $w$ has a single simple pole at the other cusp of $X_0(2)$ by the eta transformation law $w(-1/(2\tau))=1/(4096w(\tau))$. Hence $X_2$ is a coordinate on the Fricke quotient. The product $w=q\prod_{j\ge1}(1+q^j)^{24}$ increases strictly with $q\in(0,1)$. It takes the value $1/64$ at the fixed point. This proves the required monotonicity of $X_2(\ii y)$ for $y>1/\sqrt2$ and the endpoint value $1/256$. In this case $Z_2=\sum_{j\ge0}(4j)!T^j/(j!)^4$, and its equation follows also by taking consecutive coefficient ratios.

For either level, use $\LL$ of Section~\ref{sec:5} with $(T,D_T,G_\ell,H_\ell)$ in place of $(X,D,G,H)$. Both $Z_\ell$ and $y^2Z_\ell$ solve $\LL V=0$. Indeed with $\partial=\sqrt G D_T$ this equation is $\partial^3 V-H\partial V-(\partial H)V/2=0$. Differentiating $2Z\partial^2 Z-(\partial Z)^2-HZ^2$ gives zero and the cusp constant is zero. Thus $\partial^2\sqrt Z=H\sqrt Z/4$. The relation $\partial y=-1/(2\pi Z)$ shows that $y\sqrt Z$ solves the same second-order equation, proving the assertion by squaring.

For the next four lines $F=\rho Z_\ell(T)$ near $x=0$, with the following data from \cite{SL}. In IX-6 the letter $D$ again denotes $x^2-x+1$.
\[
\begin{array}{c|c|c|c}
 &R(x)=T&\rho&\ell\\\hline
{\rm VII\!-\!2a}&x^4/[4096(1+x)^2]&1+x/2&2\\
{\rm VII\!-\!2b}&x^6/(1-12x^2)^2&(1+3x)/(1-3x)&2\\
{\rm VIII\!-\!6}&x^2/[(x+9)(5x+9)]&(x+3)^2/\sqrt{(x+9)(5x+9)}&6\\
{\rm IX\!-\!6}&x^3/(1+8x^3)^2&W/[(1+8x^3)D]&6
\end{array}
\]
\begin{proposition}[CM transfer on a chosen branch]\label{thm:univcm}
Suppose $T=R(x)=X_\ell(\tau)$, with $\tau=u+\ii v$ imaginary quadratic, $v>0$, at a regular point where $T G_\ell(T) X_\ell'(\tau) R'(x)\rho(x)\ne0$. Use consistent local choices, with all displayed data finite. Suppose $F=\rho Z_\ell(T)p(\tau)$ locally and $J=\alpha F+\beta\theta F+Q/\pi$. Define
\[
 \gamma t=u-\frac{v^2}{t-u},\quad
 \sigma=X_\ell\circ\gamma\circ X_\ell^{-1},\quad
 \kappa_2=\tfrac12\sigma''(T),\quad
 \lambda=1+\frac{T G_\ell'(T)}{2G_\ell(T)}-T\kappa_2.
\]
Put $h_R=\theta R/R$ and $d_\rho=\theta\rho/\rho$. With the algebraic weight
\begin{equation}\label{eq:cm-A}
 A=\beta h_R\lambda-\alpha-\beta d_\rho
\end{equation}
we have
\begin{equation}\label{eq:cm-transfer}
 \pi(J+AF)=Q+
 \frac{\rho\beta h_R}{2v\sqrt{G_\ell(T)}}\big(p(\tau)-\ii v p'(\tau)\big).
\end{equation}
In particular, if $p$ is a polynomial over $\overline{\mathbb Q}$, the right side is algebraic.
\end{proposition}
\begin{proof}
This local form of the modular-equation method \cite{CCL,CCY,SL} retains the extra term from differentiating the period multiplier. The matrix of $\gamma$ can be taken rational since $u,v^2\in\mathbb Q$. The groups uniformizing $X_\ell$ and $X_\ell\circ\gamma$ contain a common subgroup of finite index. Indeed, after clearing denominators in $\gamma$ and its inverse, conjugation sends a sufficiently deep principal congruence subgroup into $\Gamma_0(\ell)$. Thus the two functions are algebraically dependent on a compactified common cover. Their Puiseux expansions at infinity have algebraic coefficients, since the full Atkin--Lehner quotient has one cusp and we can multiply $\gamma$ on the left by a group element to obtain an upper triangular matrix acting by a rational affine map. A dependence among finitely many monomials descends to $\overline{\mathbb Q}$ by choosing a finite basis of the coefficient rows. Choose an irreducible polynomial relation $\Phi$ over that field.

Now $\sigma(T)=T$ and $\sigma'(T)=-1$. Thus $\Phi(t,t)$ is not identically zero, which proves $T$ algebraic. The nonconstant rational map $R$ gives $x$ algebraic too. Substituting $(T+h,T-h+h^2Y)$ into $\Phi$, dividing by the highest common power of $h$ and setting $h=0$ yields a nonzero polynomial annihilating $\kappa_2$. This remains valid for a singular correspondence. It requires the choice of the correct local branch.

Since $\gamma''(\tau)=-2\ii/v$, differentiating twice gives
\[
 \frac{X_\ell''(\tau)}{X_\ell'(\tau)}-\kappa_2 X_\ell'(\tau)=\frac{\ii}{v}.
\]
The logarithmic derivative of the formula defining $Z_\ell$ now gives
\[
 (D_T+\lambda)Z_\ell(T)=\frac{1}{2\pi v\sqrt{G_\ell(T)}},
 \qquad D_T\tau=\frac{1}{2\pi\ii Z_\ell(T)\sqrt{G_\ell(T)}} .
\]
The product rule for $F$ proves \eqref{eq:cm-transfer}.
\end{proof}

\section{Three further connection formulas}\label{sec:conn}
\begin{theorem}\label{thm:connection}
Let $X_\ell(\ii y)=R(x)$ on the principal ray $y>1/\sqrt\ell$. On the following open intervals,
\[
 F=\rho Z_\ell(R)(a+b y^2),\qquad
 \begin{array}{c|c|cc}
 & x &a& b\\\hline
 {\rm VII\!-\!2a}&(w_a,2+2\sqrt2)&1/8&1/4\\
 {\rm VII\!-\!2b}&(w_b,1/4)&1/18&1/9\\
 {\rm VIII\!-\!6}&(3/5,3)&1/6&1\\
 {\rm IX\!-\!6}&(f,g)&2/9&2/3
 \end{array}
\]
with the endpoints of Section~\ref{sec:3}. For IX-6 the last formula holds throughout $(1/2,\infty)$ for the integral $F_*$ of Section~\ref{sec:13}. For $w_c<x<1/2$, that integral satisfies
\[
 F_*=\rho Z_6(R)(1/9+4y^2/3).
\]
\end{theorem}
\begin{proof}
The VIII-6 statement is Theorem 2. For the other lines take the contact $w=w_a,w_b,w_c$ respectively. Use the starred integral in IX-6 even when $\varkappa\ge1$. The branches to the left coincide with the modular solutions by \cite[Theorem A]{SL} and real analyticity up to the contact. In the first two rows $R$ increases from zero to $1/256$ on the positive interval ending at the indicated upper endpoint. In IX-6 it increases to $1/32$ at $x=1/2$. The contact lies strictly before this first critical value in each case.

\smallskip\noindent\emph{An equation for the unweighted residual.}
Let $Y,M$ be the stack and matrix in Section~\ref{sec:12}, so $\theta Y=MY$. Write $e_0=(1,0,\ldots,0)$ and recursively put
\[
 e_{j+1}=(\theta e_j+e_jM-d_\rho e_j)/h_R.
\]
Thus $e_jY=\rho D_T^j(F/\rho)$. Define the rows
\[
 r_0=G e_3+\tfrac32(D_T G)e_2+
 (\tfrac12 D_T^2G-H)e_1-\tfrac12(D_T H)e_0,\quad
 r_{j+1}=\theta r_j+r_jM .
\]
The scalar residual $E=r_0Y=\rho\LL(F/\rho)$ satisfies an auxiliary equation $\sum_{j=0}^m P_j\theta^j E=0$. To compute it, append the $j$-th unit vector to $r_j$ before eliminating the occupied pivot columns, normalizing each new pivot to one. At the first dependence take the appended entries, clear denominators and divide out the polynomial gcd. The script \texttt{lines/unweighted.py} checks $\sum P_jr_j=0$ in every coordinate and reduces $P_m$ modulo the indicated irreducible quadratic.
\[
\begin{array}{c|cc|c|c}
 & m&\max\deg P_j&\text{quadratic}&P_m(w)\\\hline
{\rm VII\!-\!2a}&2&14&7x^2+4x-4&\ne0\\
{\rm VII\!-\!2b}&2&30&72x^2+18x-1&\ne0\\
{\rm IX\!-\!6}&3&97&8x^2+4x-1&\ne0
\end{array}
\]
Although the original matrix may have poles, $E$ is analytic as a one-sided germ by Section~\ref{sec:14} and the regularity of the pullback at $w$. The polynomial equation consequently holds at $w$ as well. Since $w\ne0$, this is an ordinary point of the auxiliary equation.

\smallskip\noindent\emph{The finite jets.}
Use $h=x-w$ and $P_*,u$ from Section~\ref{sec:15}. The signed corner difference gives
\[
 \pi\Delta F=-4\sqrt{P_*}\,(u+O(h^7)).
\]
Set $U=\rho(w)u/\rho(x)$ and $T_w=R(w)$. The exact matching data below use $y_w^2=N_w/\ell$ and $X_\ell(\ii y_w)=T_w$.
\[
\begin{array}{c|c|c|c|c}
  &N_w&T_w&\lambda_w&b_*\\\hline
 {\rm VII\!-\!2a}&7&[256(11+8\sqrt2)^2]^{-1}&(9-3\sqrt2)/56&1/4\\
 {\rm VII\!-\!2b}&17&[256\cdot81(4+\sqrt{17})^4]^{-1}
 &(527-81\sqrt{17})/3536&1/9\\
 {\rm IX\!-\!6}&4&[2(43+27\sqrt3)]^{-1}&(5-\sqrt3)/18&4/3
\end{array}
\]
The CM entries agree with \cite[Tables 7 and 14]{CCY} and are independently certified in Section~\ref{sec:cert}. The series calculation in \texttt{lines/jets.py} checks $R(w)=T_w$ and
\begin{align*}
 \LL U&=O(h^m),& (D_T U)_w&>0,\\
 16P_*G(T_w)(D_T U)_w^2&=\rho(w)^2 b_*^2y_w^2,&
 \left(\frac{D_T^2 U}{D_T U}+\frac{D_TG}{2G}\right)_w&=-\lambda_w .
\end{align*}
These are calculations in $\mathbb Q(\sqrt2)$, $\mathbb Q(\sqrt{17})$, $\mathbb Q(\sqrt3)$ respectively. Expand $1/g-1$ through $h^8$, remove $h^2$, and compute the two normalized square roots $\sqrt{KB/P_*}$ and $\rho/\rho(w)$ with constant term $1$. At degree $j\ge1$ the root coefficient is half the radicand coefficient less half the sum of products of earlier positive-degree coefficients at complementary indices. Use $D_T=(R/R')\,\dd/\dd h$. Three derivatives and a test modulo $h^m$ require at most degree $m+2\le5$ of $U$, below the omitted order. In particular the left residual is zero and the right residual vanishes to order at least $m$. Uniqueness proves $E=0$ on the right.
\smallskip\noindent\emph{Matching.}
The functions $\Delta F/\rho$ and $V=b_*Z_\ell(T)(y^2-y_w^2)$ now solve the same ordinary third-order equation and vanish at $T_w$. The derivative $D_TV$ is $-b_*y_w/(\pi\sqrt{G(T_w)})$ there, equal to that of the signed difference by the squared identity and the positive sign above. Moreover
\[
 \left(\frac{D_T^2V}{D_TV}\right)_w
 =\left(\frac{D_T Z}{Z}+\frac{D_T y}{y}
             -\frac{D_TG}{2G}\right)_w
 =-\lambda_w-\left(\frac{D_TG}{2G}\right)_w
\]
by Proposition~\ref{thm:univcm}. This proves equality of the second derivatives and hence of the solutions. Adding the cusp solution gives the multiplier $1+b_*(y^2-y_w^2)$, establishing the first two rows and the stated formula on $(w_c,1/2)$.

\smallskip\noindent\emph{Passing the critical point in IX-6.}
Both $R(x)$ and $X_6(\ii y)$ have a nondegenerate maximum at $1/2$ and $1/\sqrt6$ respectively. For $R$ this follows from $1-32R=(1-8x^3)^2/(1+8x^3)^2$, and for $X_6$ from $1-32X_6=(a-9)^2/(a^2+14a+81)$ and $a'(\ii/\sqrt6)\ne0$. Taking signed square roots of these identities shows that the lift continues analytically through the critical point. For $x>1/2$ the continued lift has height $1/(6y)$ by Fricke symmetry, with $y$ again principal. The signed square root of $G$ changes sign. Differentiating $X_6(-1/(6\tau))=X_6(\tau)$ in the period formula therefore multiplies $Z$ by $6y^2$. The new multiplier is
\[
 6y^2\left(\frac19+\frac4{3(6y)^2}\right)
   =\frac29+\frac23y^2 .
\]
Analyticity of the integral in Section~\ref{sec:13} proves the claim throughout $x>1/2$. Its series interpretation is restricted to $(f,g)$.
\end{proof}
\section{Certificates by modular equations}\label{sec:cert}
The CM inputs can be compared with \cite[Tables 7, 14, 23 and 43]{CCY}. We verify the needed inputs independently using the modular-equation method and two routines from the archive for \cite{SL}. In particular the matching values of the two level-two contacts need not be assumed from a table.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}\toprule
$\ell$ & $N$ & corresponding bidegrees $(d,d)$, listed by $d$\\\midrule
2 & $3,5,7,9,15,17$ & $4,6,8,12,24,18$\\
6 & $2,3,4,5,8,13$ & $4,6,8,8,16,14$\\
14 & $3,5,9$ & $4,6,12$\\
34 & $7$ & $8$\\\bottomrule
\end{tabular}
\end{center}
In \texttt{Phi.json} each triple $(i,j,c)$ denotes $cT^iU^j$, together with its transpose for $i<j$. The certificate for $\Phi$ is the vanishing of $\Phi(X_\ell(\tau),X_\ell(N\tau))$. With $\psi(m)=m\prod_{p\mid m}(1+1/p)$, both reciprocal functions have degree
$2^{\nu(\ell)}\psi(\ell N)/\psi(\ell)$, where $\nu(\ell)$ counts distinct prime divisors, on $X_0(\ell N)$ by the index formula and Fricke symmetry. Their poles occur only at cusps. After division by the product of the two arguments to power $d$, the pole bound is $P=2d\,2^{\nu(\ell)}\psi(\ell N)/\psi(\ell)$. The integer series obtained by multiplying this expression by $q^{d(1+N)}$ vanishes modulo $q^{P+d(1+N)+1}$ in every case. This proves the relation by the degree of a principal divisor. The construction by interpolation is unnecessary for verification.

By symmetry and the Fricke involution the correspondence pairs $X_\ell(\tau)$ with $X_\ell(-N/(\ell\tau))$. On the diagonal the script \texttt{certificates.py} verifies the proposed root exactly, checks $\Phi_T=\Phi_U\ne0$, and excludes zero from the derivative of the diagonal polynomial throughout the real interval containing both the modular value and that root. Hence they coincide. At such a point
$\kappa_2=(\Phi_{TU}-\Phi_{TT})/\Phi_T$ by implicit differentiation. All algebraic reductions for these 16 inputs use at most quadratic fields. The entries for levels 14 and 34 are included as consistency checks with the modular coordinates in \cite{SL} and play no role in the proof of the other levels. The arc calculations use the same argument with the factorizations of Section~\ref{sec:arc}. A separate shorter verification of two inputs follows.

For the real enclosures in \texttt{catalog.py} the Euler series for each eta product retains both pentagonal exponents through index 16. The first omitted exponent is 425. On the imaginary rays used in these tests $y>1/4$ and $j\le34$. The total tail for each of the first three Taylor coefficients of the Euler product at $jy$ is bounded by
\[
 2(214\cdot425)^2e^{-425\pi/2}<10^{-260}.
\]
Indeed $2\pi j<214$ and the successive ratios for the bound over all integer exponents are below $0.22$. We use complex ball enclosures for the eta values off the imaginary axis.
\subsection{Two exact level-two inputs and a priority check}
\label{sec:two-level-two}
For $X=X_2$ and $\tau_N=i\sqrt{N/2}$ the entries
\[
 \begin{array}{c|cc}
 N&X(\tau_N)&\lambda\\ \hline
 9&1/(256\cdot 7^4)&3/40\\
 15&1/\big(256\cdot9(5+4\sqrt2)^4\big)&(29-9\sqrt2)/280
 \end{array}
\]
are tabulated in Campbell--Cooper--Ye, \cite[Table~7]{CCY}, which attributes the former to Ramanujan and cites Aldawoud and Sun for the latter. Here is a short certificate for both, independent of those tabulated evaluations.

Write $w=q\prod_{j\ge1}(1+q^j)^{24}$, $X=w/(1+64w)^2$.
For $p=3,5$, set $d=p+1$. The script \texttt{cm\_9\_15.py} obtains a symmetric polynomial $\Phi_p$ of bidegree $(d,d)$ in the variables $T,U$ by exact linear algebra on the coefficients of $X(\tau)^iX(p\tau)^j$ for $0\le i,j\le d$, symmetrized and reduced modulo $q^{5d^2+1}$. In each case the kernel is one-dimensional. This proves
$\Phi_p(X(\tau),X(p\tau))=0$. Indeed, divide the expression by $(X(\tau)X(p\tau))^d$. The two reciprocal functions on $X_0(2p)$ have degree $2d$ each by the index formula and Fricke symmetry. Thus the pole divisor has degree at most $4d^2$, whereas the order at infinity is at least $4d^2+1$.

Let $T=X(\tau)$, $U=X(\tau/3)$, $T'=X(-N/(2\tau))$, and put $T_0=X(\tau_N)$. Locally $T'=T_0-h+\kappa_2 h^2+O(h^3)$ with $h=T-T_0$. In both cases
\[
 \lambda=1-\frac{128T_0}{1-256T_0}-T_0\kappa_2 .
\]
For $N=9$ the fixed point of the level-two Fricke involution gives $U_0=1/256$, since there $w=1/64$. Fricke symmetry gives $\Phi_3(T,U)=\Phi_3(T',U)=0$, and
\[
 \Phi_3(T,1/256)=2^{-32}(256T-1)^2(614656T-1)^2 .
\]
Since $0<T_0<1/256$, this gives the first value in the table. As $(\Phi_3)_U\ne0$ there, put $U=U_0+e h^2+f h^3+O(h^4)$. Implicit differentiation gives
\[
 e=-\frac{\Phi_{TT}}{2\Phi_U},\qquad
 f=-\frac{\Phi_{TTT}/6+e\Phi_{TU}}{\Phi_U}.
\]
The two branches give the same $U$, so $\kappa_2=-f/e=42632156/75$.

For $N=15$ one has $\Phi_3(T,U)=\Phi_5(T',U)=0$, again by Fricke symmetry. At $\tau_{15}$ both vanish with $T'=T$. The stated $T_0$ and its quadratic conjugate $U_0$ solve these two equations by exact substitution. The script encloses both the modular and the algebraic pair in the same rectangle, using the eta series enclosures. Its interval enclosure for the determinant of the Jacobian of $(\Phi_3,\Phi_5)$ on that rectangle lies in $(-5.09,-5.08)\cdot10^{-11}$. More precisely every matrix with entries taken independently from those derivative intervals is nonsingular. The mean value theorem applied to each row therefore proves uniqueness in the rectangle. The two equations now express $T,T'$ as functions of $U$, with linear and quadratic coefficients $(a,b)$ and $(-a,d')$ respectively, $a\ne0$. Substitution gives $\kappa_2=(b+d')/a^2$, yielding the second $\lambda$ in the table.

The positive branch of VII-2a at $N=15$ has $x=2-4\sqrt2/3$. Its repeated factor has $c/b^2=9/16$, and $a_1=2/49$. The weight and right-hand side for leading coefficient one are $n+5/24$ and $49(\sqrt3+\sqrt6)/(216\pi)$, as checked exactly in \texttt{examples.py}. Thus this specialization recovers Sun's (VII2),
\[
 \sum_{n\ge0}\frac{24n+5}{784^n}\binom{2n}n T_n(4,9)^2
   =\frac{49(\sqrt3+\sqrt6)}{9\pi}.
\]
\section{Cancellation on the Fricke circle}\label{sec:arc}
A second continuation has a different character. The contact changes the integration cycle. The Fricke fixed point changes the local inverse of $X_\ell$ while the series itself stays analytic.

\begin{theorem}\label{thm:arc}
On each of the following open intervals take the lift $\tau=u+iv$, $u>0$, on the arc $|\tau|^2=1/\ell$ starting at $i/\sqrt\ell$, with $X_\ell(\tau)=R(x)$.
\[
\begin{array}{c|c|c|c}
 \text{line}& x&N_w&Q\\ \hline
 \mathrm{VII}\text{-}2\mathrm a & 2+2\sqrt2<x<\infty & 7&Q_{\rm VII-2a}\\
 \mathrm{VII}\text{-}2\mathrm b & 1/4<x<d &17&Q_{\rm VII-2b}\\
 \mathrm{VIII}\text{-}6 & 3<x<\infty &5&Q_{\rm VIII-6}
\end{array}
\]
Here $d$ is the endpoint of Section~\ref{sec:4}. The three intervals cover the entire remainders of the corresponding second components after the first critical value. At every rational $u$ in these arcs, compute $\lambda$ by Proposition~\ref{thm:univcm} and put $A=\beta(\theta\log R)\lambda-\alpha-\beta\theta\log\rho$. Then
\begin{equation}\label{eq:arc}
 \sum_{n\ge0}(n+A)a_n(x)=\frac{Q(x)}{\pi}.
\end{equation}
All parameters are algebraic. Each arc gives infinitely many different summand sequences.
\end{theorem}

\begin{proof}
First we check the domains on the series side. On VII-2a the estimate for $x>2$ in Section~\ref{sec:4} gives $\varkappa<1$ without an upper restriction. In VII-2b write $c$ for the trinomial parameter $u$ of Section~\ref{sec:2}. The sign of $c$ and $z$ changes at $1/4$. The combination $zc$ is regular there. Since $T_n(1,c)^2$ has degree at most $n$ in $c$, each $z^nT_n(1,c)^2$ is regular as well. Uniform convergence in a complex neighbourhood follows from the bound
$[4(\sqrt{|z|}+2\sqrt{|zc|})^2]^n$ near $1/4$, whose base there is $1/49$. Further along the interval, the angular integral with imaginary $\sqrt c$ gives the rate bound
\[
 4|z|(1-4c)=\frac{4x(18x^2-1)^2}{(3x+1)^2(1-12x^2)}<1.
\]
The strict inequality on $(1/4,d)$ is the sign test of Section~\ref{sec:4}. Since $d<1/\sqrt{12}$, the numerator and denominator of $R$ remain regular there. On VIII-6 rewrite the summand as
\[
 [x/(x+3)^4]^n T_n(1-x,1) T_n(\sqrt B,9)^2.
\]
It is regular at $x=3$ by parity, with limiting rate bound $1/3$. For $x>3$ the corresponding majorant has base
$x(x+1)(36-B)/(x+3)^4=x(x+1)/(x+3)^2<1$.
Strict bounds from the angular integral persist locally. These estimates prove analyticity of both sums across the indicated points.

We justify the modular lifts. On either arc $X_\ell$ is real by the Fricke symmetry and the real Fourier expansion. The reciprocal $1/X_\ell$ is holomorphic on the upper half-plane. For level two follow the arc to $u=1/2$, and for level six to $u=13/50$. No interior point has a nontrivial stabilizer. Indeed an element of determinant one in the extended group has bottom row $(\ell c/\sqrt m,d\sqrt m)$, $m\mid\ell$, with $c,d$ integral. A fixed point requires $|\ell c\tau/\sqrt m+d\sqrt m|=1$. With $c\ne0$ the imaginary part gives $m\ge\ell^2 c^2v^2$, forcing $m=\ell$ and $|c|=1$ in both interiors. Then $d=0$ by $u<1/2$. The transformation is $t\mapsto a-1/(\ell t)$ with $a$ integral, impossible since $2u$ is not an integer. Translations cannot fix an interior point. Thus $1/X_\ell$ is strictly monotone there since it is a real local coordinate. At the initial point its value is $256$ or $32$ respectively. On the level-two arc $|w|=1/64$ for the eta parameter of Section~\ref{sec:notation}, by the eta transformation law. At $u=1/2$ the product is negative real, hence $1/X_2=0$. For level six the value at $u=13/50$ is strictly between $3$ and $4$, by the complex ball evaluation of $a+81/a+14$ in \texttt{arcs.py}. The lower bound $36v^2\ge36(1/6-(13/50)^2)>3$ justifies the restriction on $m$ used above. Thus $1/X_6$ traverses the whole interval $(5,32)$ required by $3<x<\infty$. In all three rows $R$ increases strictly on the stated interval.

At the beginning of each arc the stabilizer has order two, by the same bottom-row calculation at $u=0$. The functions $X_\ell-X_\ell(i/\sqrt\ell)$ have order two, $G_\ell$ has a simple zero in the $X_\ell$-coordinate there, and $R'(x)\ne0$. On the upper half-plane the quotient $X'_\ell/(2\pi i X_\ell\sqrt{G_\ell})$ is regular across this point using the analytic square root in $\tau$. Continue around the critical value by a small detour in the complex $x$-plane, choosing the lift with $u>0$. This is possible by local degree two. Both sums are analytic in a full disk there, and all $Q$ are regular with the indicated real signs. The post-contact identities therefore continue with
\[
 F=\rho Z_\ell(R)p(\tau),\qquad p(t)=\frac{1-\ell t^2}{1+N_w},
 \qquad J=\alpha F+\beta\theta F+Q/\pi.
\]
The sign of the continued $\sqrt G$ on the arc will not matter. For rational $u$, $v^2=1/\ell-u^2$ is rational, so $\tau$ is CM. Applying the product rule in Proposition~\ref{thm:univcm} gives
\[
 \pi(J+AF)-Q=
 \frac{\rho\beta\theta\log R}{2v\sqrt G}
 (p(\tau)-ivp'(\tau))=0
\]
because the last parenthesis is $(1-\ell|\tau|^2)/(1+N_w)$. In particular $A$ is real since $F,J,Q$ are real and $F\ne0$ by the period formula ($p$ has only real zeros). Each interval contains infinitely many admissible $u$ and the rational function $a_1(x)$ is nonconstant. This completes Theorem~\ref{main:C}.
\end{proof}

\sub{The critical points}
At each transition $x_0=2+2\sqrt2,1/4,3$ respectively, the period multiplier tends to $2/(1+N_w)$ and the singularity of the logarithmic derivative quotient defining $Z_\ell$ is removable in the lift. Since $\beta(x_0)=0$ and $\theta F$ is bounded by normal convergence, the limiting evaluation is
\[
 \pi(J(x_0)-\alpha(x_0)F(x_0))=Q(x_0).
\]
This avoids evaluating the inverse derivative at an elliptic point.
\sub{Two exact arc points}
Let $\tau_2=(1+i\sqrt7)/4$, $\tau_6=(1+i\sqrt5)/6$. Their primitive quadratic equations are $2t^2-t+1=0$ and $6t^2-2t+1=0$, with discriminants $-7,-20$. At these points the transformations fixing them in Proposition~\ref{thm:univcm} are
\[
 \begin{pmatrix}1&-2\\4&-1\end{pmatrix}
 =\begin{pmatrix}1&0\\4&1\end{pmatrix}\begin{pmatrix}1&-2\\0&7\end{pmatrix},\qquad
 \begin{pmatrix}1&-1\\6&-1\end{pmatrix}
 =\begin{pmatrix}1&0\\6&1\end{pmatrix}\begin{pmatrix}1&-1\\0&5\end{pmatrix}.
\]
Consequently the symmetric correspondences $(\ell,N)=(2,7),(6,5)$ in Section~\ref{sec:cert} apply by translation and $\Gamma_0(\ell)$ invariance. The diagonal root isolation and the second derivatives in \texttt{arcs.py} give
\[
\begin{array}{c|ccc}
 &T&\kappa_2&\lambda\\\hline
 \tau_2&1/81&21303/175&8/35\\
 \tau_6&1/16&136/5&2/5.
\end{array}
\]
These certificates use only the upper half-plane values of eta and the polynomial relations, independently of the continuation argument.

On VII-2a, $x=8$ yields Sun's VII1, since $T_n(-6,2)^2=T_n(6,2)^2$,
\[
 \sum_{n\ge0}(221n+28)\Cen T_n(6,2)^2/450^n=2700/(7\pi).
\]
On VII-2b put $s=\sqrt{21}$, $x=(s-3)/6$. We obtain
\begin{align}
 &\sum_{n\ge0}\left(n+\frac{9622-932s}{27965}\right)
 \Cen T_n\!\left(1,\frac{27-7s}{150}\right)^2
 \left(\frac{447-98s}{75}\right)^n \notag\\
 &\hspace{35mm}=\frac{1}{\pi}\sqrt{\frac{389112+85208s}{4468807}}.\label{eq:21}
\end{align}
On VIII-6 take $x=(27+18\sqrt5)/11$, the positive root of $11x^2-54x-81=0$. Then $T=1/16$, and homogeneity with $s=\sqrt5$ gives
\begin{align*}
 &\sum_{n\ge0}\left(n+\frac{63-12s}{190}\right)
 \left(\frac{48s-102}{25}\right)^n
 T_n\!\left(1,\frac{469-144s}{3844}\right)
 T_n\!\left(1,\frac{2-5s}{48}\right)^2\\
 &\hspace{42mm}=\frac{3200\sqrt3+1466\sqrt{15}}{6897\pi}.
\end{align*}
 The files \texttt{arc7.py} and \texttt{arcs.py} check these simplifications by exact substitution, with independent direct sums for level two.
The level-two arc formula \eqref{eq:21} deserves a stronger caveat. It lies on Zudilin's curve $v(1-3U)^2=2U$ in \cite[Theorem 1 and (7)]{Zud14}. With $s=\sqrt{21}$ and $U=(27-7s)/150$ one has $v=2(447-98s)/75$. Moreover
\[
 \frac{U}{1-4U}=\frac{V}{1+5V+8V^2},\qquad
 V\in\{(s-5)/16,-(5+s)/2\}.
\]
The corresponding values of $V/(1+4V)^3$ are $-2/(23+7s)$ and $2/(3(417+91s))$. Both are entries at $N=9$ in the negative and positive parts of \cite[Table 16]{CCY}. The algebra is checked in \texttt{examples.py}. The interest here is the same specialization obtained from the Fricke arc at a different level. We do not claim priority for that series.

\section{Further real CM evaluations}\label{sec:examples}
On the imaginary axis the factor in \eqref{eq:cm-transfer} is $a-b y^2$ when $p(\tau)=a-b\tau^2$. In particular, setting $y=\sqrt{N/6}$, $T=X_6(\ii y)$ and
\[
 x=\left(\frac{1-16T+\sqrt{1-32T}}{128T}\right)^{1/3},
\]
the larger positive inverse on IX-6 gives
\begin{equation}\label{eq:ix}
 \pi\sum_{n\ge0}(n+A)a_n(x)=
 Q_{\rm IX-6}+\frac{\rho\beta h_R}{2y\sqrt{G_6(T)}}\frac{2-N}{9}
\end{equation}
for every rational $N>1$ with $f<x<g$. Indeed $R(1/(4x))=R(x)$, and the substitution inverts the decreasing branch. Among integral $N>1$ precisely $2,\ldots,7$ are admissible. The inverse increases with $N$, and the certified enclosures for $N=2,7,8$ are respectively $(0.793,0.795)$, $(2.395,2.397)$ and $(2.802,2.804)$, by the eta bounds of Section~\ref{sec:cert}. These lie on the required sides of the endpoints in Section~\ref{sec:4}. All six constants are positive, as verified by interval substitution in \texttt{ix.py}. At $N=2$ the second term vanishes. With $x=2^{-1/3}$ this gives
\begin{align*}
 &\sum_{n\ge0}\left(n+\frac{1406-412x-336x^2}{3795}\right)
 \Cen\frac{T_n(4+8x+8x^2,1)\,T_n(2-4x^2,1)}{(68+104x+112x^2)^n}\\
 &\hspace{27mm}=\frac{\sqrt3(904+112x+136x^2)}{2277\pi}.
\end{align*}
Here $T=1/50$, $\lambda=2/9$ by Section~\ref{sec:10}. Reducing the expressions of Sections~\ref{sec:2}--\ref{sec:3} and \eqref{eq:cm-A} modulo $2x^3-1$ gives the displayed parameters.

\sub{The second preimage of the contact}
Taking $N=4$ gives $x=(1+\sqrt3)/2=1/(4w_c)$. The formula simplifies to
\begin{equation}\label{eq:ix4}
 \sum_{n\ge0}\frac{39n+10-4\sqrt3}{(208+120\sqrt3)^n}
 \Cen^2 T_n(8+6\sqrt3,1)=\frac{51+29\sqrt3}{\pi}.
\end{equation}
Indeed write $s=\sqrt3$. We have $\beta_1=8+6s$, $\beta_2=2$, $\rho=(15+6s)/13$, $\alpha+\beta d_\rho=-1/3+5s/117$, $\beta h_R=-(6+4s)/13$, and $Q=(408+232s)/351$. Using the $N_w=4$ row of Section~\ref{sec:conn} in \eqref{eq:ix} gives $A=(10-4s)/39$ and the constant $(51+29s)/39$ before rescaling. These substitutions are checked exactly in \texttt{ix\_exact.py}. The original contact $w_c$ lies in the gap. The larger preimage lies in a strict convergence component.

\subsection{Two more points on VII-2a}
First take $N=9$ and use $y=\sqrt{N/2}$, $T=X_2(iy)$ and $D=T\,d/dT$. In this case
\[
 T=\frac1{256\cdot7^4},\qquad
 (D+3/40)Z_2(T)=\frac1{2\pi y\sqrt{1-256T}}.
\]
These classical inputs, including Ramanujan's evaluation, are proved again in Section~\ref{sec:two-level-two}. Solving $R(x)=T$ gives $49x^2=4(1+x)$ on the positive branch. Put $s=\sqrt2$,
\[
 x=\frac{2+10s}{49},\quad z=\frac{265s-151}{19600},\quad
 A=\frac{200548-15725s}{741566},\quad
 C=\frac{465400\sqrt6+1077000\sqrt3}{1112349}.
\]
Then
\begin{equation}\label{eq:9}
 \sum_{n\ge0}(n+A)\Cen T_n(2-x,2)^2 z^n=\frac C\pi .
\end{equation}
Indeed $0<x<(4\sqrt2-2)/7$. Thus the cusp branch applies. For this line set $P_a=7x^2+4x-4$ and
\[
 c_0=\frac{-4x^2(x+1)+x(x+1)(x^2-4x-4)}{(3x+2)P_a},\qquad
 d_0=\frac{2(x+2)^2(x^2-4x-4)}{(3x+2)P_a}.
\]
The chain rule gives $J=c_0F+d_0(1+x/2)DZ_2(T)$.
Consequently $A=3d_0/40-c_0$ and $C=d_0(1+x/2)/\sqrt{18(1-256T)}$. Substitution gives the displayed constants. An independent check of the algebra is in \texttt{examples.py}.

For comparison with \eqref{eq:9}, on VII-2a now take $N=5$. Put $s=\sqrt{10}$, $x=2(1+s)/9$. Then $T=1/(256\cdot81)$, $\lambda=1/10$ and
\begin{align*}
 \sum_{n\ge0}\left(n+\frac{508-23s}{1674}\right)
 \Cen T_n(2-x,2)^2 \left(\frac{13s-31}{720}\right)^n
 =\frac{1520+1020\sqrt2+1608\sqrt5+755s}{5022\pi}.
\end{align*}
Indeed this time $C=-C_0/2+Q_{\rm VII-2a}$ with $C_0=d_0(1+x/2)/\sqrt{10(1-256T)}$ by \eqref{eq:cm-transfer}. Reduce using $\sqrt{1+x}=3x/2$ and $s^2=10$. The identity tests the moment correction independently of the example on the cusp side.

\input{vii14b}
For another check on reality, $p$ has only real roots. The formula for $F$ in Theorem~\ref{thm:arc14} therefore has no zero on the open arcs. Since $\rho/g$ is real on the second arc, the displayed right sides of the moment evaluations are real. Thus $A$ is real by the reality of the sums. This proves Theorem~\ref{main:D}.

\input{geodesic}
\input{catalogue}

\input{guide}
\section{Scope and further questions}
The first-moment formulas describe strict angular convergence. The imaginary-axis and Fricke-arc formulas use specified lifts and their stated intervals. Neither classification settles every possible transformation of the series or every endpoint of conditional convergence. The level-30 transfer in \cite[Theorem A]{MPVIII} concerns another curve of type VIII in the setting of \cite{Sun20}. We have not located these five nonzero correction functions as interval identities in the sources reviewed here. A change of variables could identify individual CM specializations with earlier evaluations. We make no general priority claim for such specializations. In particular, the proof of N16 concerns a prediction already made public in \cite{SL}.

The argument isolates a computational question for other trinomial curves. Can one determine the coefficient of the radical correction from the change of an integration cycle, without eliminating a large system of derivatives? The unweighted connections and the normal derivative are distinct pieces of information. The geometric viewpoint of \cite{K3II} provides a framework for this question.

\input{simultaneous}
\section{Code and reproducibility}\label{sec:code}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/Iplus/}. The principal entry points are \path{Code/Iplus/verify.py}, \path{Code/Iplus/cm_modeq.py}, \path{Code/Iplus/arc14.py}, \path{Code/Iplus/anchor14.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

Run \texttt{python -B verify.py} in the extracted directory after installing \texttt{requirements.txt}. Use Python 3.12 with assertions enabled. All polynomial operators in the archive have coefficients in ascending order, first by the power of $\theta$, then by the power of $x$. The symmetric basis for modular equations is constructed in \texttt{modular6.py}. Each script runs in a separate process to isolate the series precision.
\begin{center}\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lp{9.5cm}@{}}\toprule
Under \texttt{checks/} & What is checked\\\midrule
\texttt{n16/} & Orders four and six, logarithmic corner coefficients, modular equations, CM constants and both right-hand evaluations.\\
\texttt{lines/viii/} & Independent polynomial and triangular checks, interval estimates and selected coefficient comparisons.\\
\texttt{lines/regions.py} & Real sign cells and the four corner factorizations for IX.\\
\texttt{lines/ode.py} & Reconstruction of the six scalar equations and comparison with stored polynomials, initial orders and indicial equations.\\
\texttt{lines/point.py} & Imports the three local calculations from \texttt{jets.py} and checks the telescoping calculation for VII-14b.\\
\texttt{lines/check.py} & Restricted rows, intersections, elimination and classical points.\\
\texttt{lines/pencil.py} & Substitution into Hughes's integrand and corner tests.\\
\texttt{lines/direct.py} & Additional floating-point tests away from the contact points.\\\bottomrule
\end{tabular}\end{center}
The exact calculations establish finite polynomial and series identities. The convergence, continuation, matching and modular arguments are given in the text. Numerical agreement is a diagnostic only. The DOI cited in \cite{SL} identifies the earlier code. The files accompanying this draft have no separate archival DOI.
The additional script \texttt{lines/unweighted.py} and the extended \texttt{lines/jets.py} verify Section~\ref{sec:conn}. Under \texttt{checks/cm/}, \texttt{certificates.py} verifies the integer correspondences, \texttt{cm\_9\_15.py} checks the two composite inputs separately, and \texttt{arc7.py}, \texttt{arcs.py}, \texttt{examples.py} and \texttt{ix\_exact.py} check the exact specializations. The script \texttt{ix.py} independently sums both moments for $N=2,\ldots,7$ on the larger root with rigorous ball arithmetic. The total error is below $10^{-54}$ in each case, using the geometric tail estimate
\[
 \sum_{n\ge m}|n+A|\varkappa^n
 \le \varkappa^m\left(\frac{m+|A|}{1-\varkappa}
                  +\frac{\varkappa}{(1-\varkappa)^2}\right).
\]
The scripts \texttt{arc14.py} and \texttt{anchor14.py} at the top level check the level-fourteen correspondence and root isolation. All checks for this manuscript use deterministic CPU computations with Python, FLINT, SymPy and mpmath. The finite certificates supplement the analytic proofs. No formal proof assistant is required.

\section*{Provenance statement}
This joint review draft builds on \cite{SL}. The first author's work on N16, the five corrections and the comparisons in Sections~\ref{sec:17}--\ref{sec:20} is combined here with further work on the unweighted branches and CM applications. OpenAI's ChatGPT and Codex assisted mathematical exploration, proof development, symbolic and numerical calculations, literature comparison and preparation of the English text. The combined manuscript awaits review by both authors.

\end{document}

%% file: vii14b.tex
\section{Two CM arcs on the separated component of VII-14b}\label{sec:vii14b}

The ordinary-point argument already determines $Q=Q_{\rm VII\text{-}14b}$.
We now identify the period itself. This section uses the rational
period space of \cite{K3II}. Put $a=(1+2\sqrt2)/7$, $T=x^2=X_{14}(\tau)$,
$G(T)=(1-4T)(1-18T+49T^2)$ and
\[
 \rho=\ii(1-5x^2)\sqrt{(1+2x)/(2x-1)},\qquad
 p(t)=7t^2-4t+\tfrac12=7(t-2/7)^2-1/14 .
\]
Write $\tau=u+\ii v$ with $v>0$, distinct from the trinomial parameters.
The table fixes the lift and root. Stop the second row at $x=c$.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$x$&$u$ before stopping&circle&$g$&$s$\\\midrule
$(1/2,a)$&$(1/4,1/3)$&$|\tau-2/7|^2=1/98$&$\sqrt{G(T)}$&$1$\\
$(a,c)$&$(1/3,1/2)$&$|\tau-1/2|^2=1/28$&$\ii\sqrt{-G(T)}$&$-1$\\
\bottomrule
\end{tabular}
\end{center}
\begin{theorem}\label{thm:arc14}
On these two intervals one has
\[
 F(x)=s\,\rho\,\frac{X_{14}'(\tau)}{2\pi\ii T g}\,p(\tau).
\]
For rational $u$ put $Z=X_{14}'/(2\pi\ii T g)$ and
$\lambda=(\ii/v-X_{14}''/X_{14}')T/X_{14}'+1+TG'/(2G)$.
With $A=2\beta\lambda-\alpha-\beta\theta\log\rho$ one has
\[
 \pi(J+AF)=
 \begin{cases}
 Q,&1/2<x<a,\\[2pt]
 Q-\dfrac{\rho\beta}{vg}(3u-1),&a<x<c .
 \end{cases}
\]
The values $x,A$ and both right sides are real algebraic.
At $x=a$ the unweighted formula has a removable limit.
\end{theorem}
\begin{proof}
\noindent\emph{The modular arcs.}
Write $H=(\eta_2\eta_{14}/(\eta_1\eta_7))^3$,
$T=(9+H^{-1}+8H)^{-1}$, $D=(2\pi\ii)^{-1}d/d\tau$.
On the genus-one curve $X_0(14)$ the eta criterion gives $H$
simple zeros at the cusps of denominators $7,14$, simple poles at
$1,2$, and $f=\eta_1\eta_2\eta_7\eta_{14}$ a generator of weight-two
cusp forms. Consequently
\[
 (DH/f)^2=(1+H)(1+8H)(1+5H+8H^2).
\]
Indeed the degree-two deck transformation acts by $-1$ on the
holomorphic differential, so the left side is a polynomial of
degree at most four in $H$ by its poles. Comparing through $q^4$
gives $1,14,61,112,64$ in ascending powers of $H$. The critical
values of $T$ are therefore $1/(9\pm4\sqrt2),1/4,\infty$, all with
ramification index two. The covering group is $\Gamma_0(14)^+$
as in \cite{SL}.

The relevant endpoints in order are
\[
 t_0=1/4+\ii\sqrt7/28,\qquad
 t_a=1/3+\ii/\sqrt{126},\qquad t_\infty=1/2+\ii\sqrt7/14 .
\]
A fixed point in the Atkin--Lehner coset of determinant $m\mid14$
has trace zero by the ramification indices, hence form
$\tau=(mk+\ii\sqrt m)/(14j)$ with $14j/m\mid mk^2+1$.
Our points correspond to $(m,k,j)=(7,1,2),(14,1,3),(7,1,1)$.
Their values of $1/T$ lie within $10^{-5}$ of $4,9-4\sqrt2,0$,
respectively, by the eta products. This selects them exactly.
On the two arcs, reflection $\tau\mapsto-\bar\tau$ followed by
$\left(\begin{smallmatrix}4&1\\14&4\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}7&3\\14&7\end{smallmatrix}\right)$,
respectively, fixes $\tau$. Hence $T$ is real. Since $v\ge1/\sqrt{126}$,
one needs $1\le j\le3$. Substitution in the divisibility condition
with $1/4\le mk/(14j)\le1/2$ and this height bound leaves only the
three endpoints on the arcs. There are no other poles, so
$T$ increases on each arc.

\smallskip\noindent\emph{The period space.}
On a small regular subinterval choose the two circles of the
trinomial constant terms with radii $\sqrt{|u_{\rm tri}|}$, where
$u_{\rm tri}$ is the coefficient in $T_n(1,u_{\rm tri})$.
Strict angular convergence makes the geometric expansion uniform.
Integrating the central binomial variable first lifts the two-torus
to the double cover with the square root starting at one. This
is a rational cycle and the radii can be kept fixed locally.
Theorems 5.1 and 8.1 of \cite{K3II} give
$F=\rho Z\,b(\tau)$ for $b\in\Q[t]_{\le2}$. Indeed the moving
rational periods are spanned by the cusp period and its continuations,
which transform by signed rational multiples of $(c\tau+d)^2$.
Three independent translates span the quadratic polynomials.
Changing square roots here only introduces a sign.
The representation holds on either open arc by real analyticity.
At zeros of the base with unbounded $u_{\rm tri}$ use the polynomial
presentation in $z,zu_{\rm tri}$ from the ordinary-point argument.

At $t_a$ put $w=\tau-1/3$ and $b_0=1/\sqrt{126}$.
The stabilizer $\tau\mapsto(14\tau-5)/(42\tau-14)$ sends
$w$ to $-b_0^2/w$. Both $F$ and $\rho$ are holomorphic in $T$
near $a^2$ with the chosen local root $x$. The root of $G(T)$
as a function of $\tau$ has a simple zero, hence changes sign under
this involution. Differentiating $T$ gives
\[
 b(1/3+w)=-w^2 b(1/3-b_0^2/w)/b_0^2 .
\]
Consequently $b(1/3+w)=A_0(w^2-b_0^2)+B_0w$ with
$A_0,B_0\in\Q$. The complex value at $t_a$ determines both
coefficients, since $-2b_0^2$ is real and $\ii b_0$ imaginary.

\smallskip\noindent\emph{Determination of that value.}
At $x=a$ the sum has only even terms and equals the level-two period
at $X_2=1/[256(11+8\sqrt2)^2]$. Write
$E(\tau)=D\log((\eta_2/\eta_1)^{24})$.
The positive level-two branch is $E$, by differentiation of
$X_2=w_2/(1+64w_2)^2$ with $w_2=(\eta_2/\eta_1)^{24}$.
Here $X_2(\ii\sqrt{7/2})=X_2(3t_a)$ by Fricke and translation.
The degree-eight modular equation for multiplier seven specialized
on the diagonal has a unique distinct root in $(7,8)10^{-6}$,
namely the displayed $X_2$. The root count, substitution and eta
bound are checked in \texttt{anchor14.py}. For the modular equation
multiply by $(X_2(\tau)X_2(7\tau))^{-8}$ and compare the
Laurent series through degree 256. The total pole degree on
$X_0(14)$ is at most $2\cdot8\cdot16=256$ by the cusp orders.
The Fricke transformation of $E$ gives $F(a)=E(3t_a)/7$.

To compare the two levels let $R_*=(E(3\tau)/Z)^2$. This is a
function on $X_0(42)$. At the zeros of $G$, both $(DT)^2$ and
$G$ vanish to order two. At the cusps $Z^2$ is nonzero. Its only
zeros are at the poles of $T$, where their order is twice the pole
order. The map $T$ has degree $16$ on $X_0(42)$. Hence each
$R_*^i T^j$, $2i+j\le16$, has polar divisor bounded by
$16(T)_\infty$, of degree 256. The integer vector in
\texttt{ratio14.json}, in increasing lexicographic order $(i,j)$,
annihilates the first 258 Taylor coefficients of the 81 monomials.
Thus it gives an identity. The computation uses
$V=q/T$ and $R_*=G(T)E(3\tau)^2/(1-DV/V)^2$ with integer arithmetic.
At $T=a^2$ the polynomial in $R_*$ factors, up to a constant,
as the square of a product of two monic quadratics. Their linear
coefficients are $(-186464+102848\sqrt2)/27783$ and
$(64160+47680\sqrt2)/27783$. Both discriminants are negative.
The second has the root $49\rho(a)^2p(t_a)^2$ in
$-3<\Re R_*<-2$, $3<\Im R_*<4$. This box contains no other root.

To select the box evaluate
$R_*(t_a)=E(3t_a)^2G'(a^2)a^4/(2D^2T(t_a))$ by the eta products.
For the sign, take the tangent $\xi=\pm(1-\ii(1/3-m)/b_0)$
pointing into the arc with centre $m$ (minus on the first).
The real part of
\[
 \frac{\rho(a)p(t_a)\,2\pi\ii\,D^2T(t_a)\xi}
 {a^2\,g_0\,E(3t_a)/7},\qquad g_0=1,\ii
\]
lies in $(8,9)$ and $(-16,-15)$, respectively. The omitted
factor from $g$ is positive. These bounds follow by truncating each
Euler pentagonal sum after 25 pairs and propagating intervals for
two derivatives. For $|q|<0.58$ the omitted exponents start at 1001,
and the error in each unit series coefficient through order two is
at most $3(14\cdot1001)^2(0.58)^{1001}$. This proves
$b(t_a)=s p(t_a)$ and fixes the entire polynomial.

Finally rational $u$ gives imaginary quadratic $\tau$ by the circle
equations. The CM derivative identity gives
$2\pi v g(D_T+\lambda)Z=1$ with $D_T=T\,d/dT$ and $\lambda$
algebraic. Indeed the rational fractional involution fixing $\tau$
with derivative $-1$ induces an algebraic correspondence on $T$.
Its quadratic Taylor coefficient is $(X_{14}''/X_{14}'-\ii/v)/X_{14}'$
by twice differentiating. Hence $\lambda$ is algebraic, and is real
by reflection in the circle or by complex conjugation of the
correspondence on this branch. Differentiating $p$ gives the factor
$p(\tau)-\ii v p'(\tau)=7|\tau-2/7|^2-1/14$.
It is zero on the first arc and $3u-1$ on the second.
Adding the proved correction $Q$ gives the claimed evaluations.
\end{proof}

%% file: geodesic.tex
\subsection{Which arcs can cancel the reference term?}
A useful consequence of the derivative calculation is that the
cancellation sets can be read from the quadratic polynomial. Suppose
on a regular lift $F=\rho Zp(\tau)$ with a real polynomial
$p(t)=a+bt+ct^2$ and the first moment correction $Q/\pi$ known.
At a CM point $\tau=u+\ii v$ the coefficient of the reference term,
after removing the factor $\rho\beta h_R/(2vg)$, is
\[
 p(\tau)-\ii v p'(\tau)=a+bu+c(u^2+v^2).
\]
If $c\ne0$ its zero set in the upper half-plane is empty unless
$b^2-4ac>0$. Otherwise it is the semicircle of centre $-b/(2c)$
and radius $\sqrt{b^2-4ac}/(2|c|)$. If $c=0$ and $b\ne0$ one
obtains a vertical line, and the constant case is immediate.
This follows by completing the square. Thus for nonzero rational
$p$ with a nonempty zero set one obtains a hyperbolic geodesic
with a dense set of CM points: take rational abscissae on the
circle or positive rational heights on the vertical line. Only an
arc on which the prescribed real series represents the indicated
cycle yields evaluations of that series. The second VII-14b arc
demonstrates why identifying the geodesic alone is insufficient.

For a numerical check of the signs, take $u=k/200$ for
$56\le k\le90$ on the arcs of Theorem~\ref{thm:arc14}. The script
\texttt{arc14\_samples.py} in the supplementary catalogue evaluates
both derivatives of the eta products and sums each series directly.
The 35 pairs of discrepancies, including elementary tail bounds,
are below $10^{-38}$. These checks are independent of the level-42
polynomial computation. They are not used to select its root.

%% file: catalogue.tex
\section{A reproducible grid on the original components}
\label{sec:dataset}
The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{public numerical catalogue}
uses only the original components. It is possible to specify the
entries exactly without storing algebraic numbers of large degree.
For every indicated branch take $y=\sqrt{N/\ell}$ and choose the
root of $R(x)=X_\ell(\ii y)$ tending to zero with the given sign.
With $T=R(x)$ take the weight in \eqref{eq:cm-A} and set
\[
 C=\frac{\rho\beta h_R}{2y\sqrt{G_\ell(T)}} .
\]
In the tables of the repository the weight shift $A$ is called
\texttt{W}. The bounds use the unrounded constants.

\begin{proposition}
Take all integers from the indicated starting values through $256$,
and all strict half-integers between those starting values and $100$.
The resulting $3637$ rows satisfy
$\sum_{n\ge0}(n+A)a_n(x)=C/\pi$ with algebraic $x,A,C$ and $C\ne0$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Line & Positive start & Negative start & Rows\\\midrule
VIII-6&8&14&670\\
VII-14a&---&3&351\\
VII-14b&4&6&694\\
VII-2a&8&36&626\\
VII-2b&18&36&606\\
VII-34&4&---&349\\
IX-6&8&---&341\\\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
The eta formulas give $X_\ell(\ii y)>0$ on $y>1/\sqrt\ell$.
An elliptic stabilizer with nonzero bottom-left entry in the
normalized Atkin--Lehner group has that entry of absolute value
at least $\sqrt\ell$. Hence no such stabilizer occurs on this
open half-line. The Hauptmodul decreases there by its cusp expansion.
On VIII-6 the chosen inverses remain in $[-3/35,1/3]$,
on VII-14a in $[-1/9,0)$, on VII-14b in $[-1/7,1/5]$ and
on VII-34 in $(0,1/4]$. On IX-6 take the smaller positive root,
at most the smaller solution of $R=1/896$. These bounds follow
by monotonicity of the rational functions up to the starting
values, or the endpoints in \cite[Theorem D]{SL}. All these segments
lie on the original components. The positive level-two branches
remain before their respective contacts at $N=7,17$. On the negative
branches one has $|x|<1/20,1/80$ respectively by substitution at
$N=36$ with the eta bounds below. The strict intervals of
Section~\ref{sec:3} therefore apply. The chain rule in
\eqref{eq:cm-transfer} now gives the assertion with $Q=0$ and
the constant polynomial $p=1$.

For a finite check of regularity and $C\ne0$, the public
\texttt{catalog.py} evaluates $X$ and its first two derivatives
with interval arithmetic. Use Euler's pentagonal sums through
16 pairs. The smallest omitted exponent is $425$ and $y>1/4$.
For every eta factor of index at most $34$ a common tail bound
for the unit series and its first two Taylor coefficients is
$2(214\cdot425)^2\exp(-425\pi/2)<10^{-260}$. Indeed one can sum
over all subsequent integer exponents, with ratio below $0.22$.
Radicals are chosen with the specified signs. For the cubic inverse
on VII-2b bracket the positive zero of $t^3+12\sqrt{T}\,t^2-\sqrt T$
by opposite signs, using monotonicity, and then choose the sign of
$x$. The intervals exclude zero from $C$ and all denominators and
give strict angular rate below one at every point.
\end{proof}

\subsection{Comparisons}
After reduction $N/\ell=a/b$ the discriminant of $b\tau^2+a=0$
is $-4ab$. There are 910 distinct discriminants. Independent sums
using the trinomial recurrence check both moments with the geometric
tail bound of Section~\ref{sec:code}. The largest computation uses
25,834 terms. In every case both discrepancies are below $10^{-32}$.
The first coefficients are pairwise distinct by interval comparison.

The comparison with \cite{Atlas} uses revision \texttt{0ac57ff}.
Of 1,773 rates in 71 families, the only matching rows in our grid
are VII-2a at positive $N=15$ and VIII-6 at positive $N=17$, using
relative tolerance $10^{-9}$ and absolute floor $10^{-18}$.
The first recovers Sun's VII2. The second shares rate $16/81$
with the double-binomial entry ZW405. They already differ in the
first weighted coefficient after division by the constant term.
Here $a_1(1+A)/A$ lies in $(0.088,0.090)$. For ZW405 the
coefficient is $1546(1+2c+2c^2)/(16\cdot181)$ with $c=1/18$,
in $(0.595,0.597)$, as checked by \texttt{double\_sum.py}.
This does not exclude an indirect transformation. An independent test up to permutation and
homogeneity uses the three ratios $c_i/b_i^2$ against 18 trinomial
Atlas entries, the fifteen entries of \cite{SL} and the two level-six
values of the present study. Nine rows survive, including VII2 and
eight overlaps with the earlier named entries.

For the 65 classical arrays in the comparison of \cite{SL} based on
\cite[Table 4]{CCY}, a narrower exclusion is rigorous. With target
array $D$ normalized to first coefficient one and reference $B$,
equality term by term up to geometric rescaling and linear weights
with nonzero constant terms would imply
$(1+nu)B_n=y^n(1+nw)D_n$ with $y\ne0$. Form the minors on triples
$123$ and $124$ of the rows $(nB_n,-ny^nD_n,B_n-y^nD_n)$.
Both would vanish at $y$. Remove monomial powers and form their
resultant. All $236405$ interval Sylvester determinants in
\texttt{direct\_test.py} exclude zero. These calculations leave
open nonlinear transformations and priority of individual identities.

%% file: guide.tex
\clearpage
\section*{Seven Lines. An index of explicit evaluations}
The following table identifies a formula by its parameter, its primitive order discriminant $\Delta$ and the shift $W$ after dividing by the coefficient of $n$. Thus $a_0=1$ and the identity reads $\sum(n+W)a_n=C/\pi$. The last column refers to the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{3,637-row public grid at 6daf5c1}. A sign is the branch actually listed. A number following $<$ is the starting $N$ on the indicated branch.
\begin{center}\small
\renewcommand{\arraystretch}{1.19}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrlr@{}}\toprule
Label&Line&$N$&$x$&$\Delta$&$W$&Grid\\\midrule
N1&VII-14a&2&$-1/9$&$-28$&$191/702$&$-\,{<}3$\\
N2&VII-14b&3&$1/5$&$-168$&$1/12$&$+\,{<}4$\\
N3&VII-14b&5&$1/7$&$-280$&$17/364$&$+$\\
N4&VII-14b&5&$-1/7$&$-280$&$7409/21924$&$-\,{<}6$\\
N5&VII-34&5&$-2/5$&$-340$&$114337/618800$&other ray\\
N6&VII-2a&11&$2/9$&$-88$&$173/756$&$+$\\
N7&VII-2b&29&$1/54$&$-232$&$783407/3813355$&$+$\\
N8&VII-2b&65&$(33-4\sqrt{65})/294$&$-520$&$58603/367575$&$+$\\
N9&VIII-6&7&$1/3$&$-168$&$67/270$&$+\,{<}8$\\
N10&VIII-6&13&$1/11$&$-312$&$347/1716$&$+$\\
N11&VIII-6&17&$3/65$&$-408$&$52137/287300$&$+$\\
N12&VIII-6&13&$-3/35$&$-312$&$1801/8050$&$-\,{<}14$\\
N13&VIII-6&17&$-3/67$&$-408$&$17169/88172$&$-$\\
N14&IX-6&10&$(2-\sqrt3)/4$&$-60$&$1627/9750$&$+$\\
N15&IX-6&7&$(5-\sqrt{21})/4$&$-168$&$131/735$&$+\,{<}8$\\
VII7&VII-34&3&$1/4$&$-408$&$435257/2800512$&$+\,{<}4$\\\midrule
N16&VIII-6&3&$9/7$&$-8$&$39/140$&second\\
\bottomrule
\end{tabular}
\end{center}
\noindent\textbf{Attribution.} In \emph{Seven Lines of Trinomial Series for $1/\pi$ and Their Ramanujan--Sato Evaluations}, \href{https://hexagonmath.org/2612.09664v1}{HexagonMath 2612.09664v1}, Pineda Montoya and Men\dj{}u\v{s}i\'c present N1--N15 and prove them in Theorem C. Its sixteenth evaluation is Sun's VII7, with earlier proofs credited there. Eight of the sixteen occur in the grid. For $\tau=i\sqrt{N/\ell}$ reduce $N/\ell=a/b$ and take $\Delta=-4ab$. At N5 use $34\tau^2-34\tau+11=0$ instead.

\smallskip\noindent\textbf{Why N16 is separate.} Equation (8.3) of the original is a numerical observation. Its proof is Corollary B of the companion draft \emph{First-moment corrections and CM evaluations on seven real families of trinomial series}, following the continuation argument of Men\dj{}u\v{s}i\'c. The grid entry at $N=16$ is unrelated. The two columns $N$ and $x$ must be read together.

\smallskip\noindent\textbf{Repeated presentations.} At $N=7$ the larger IX-6 root $(5+\sqrt{21})/4$ gives N15 again. Companion study XVI, Section \emph{Which summands actually coincide?}, identifies all six repeated pairs in the extended selection. Equality of discriminants alone would miss some matches and merge unrelated rows, including N3 and N4.

\smallskip\noindent\textbf{Proof locations.} The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{expanded equation index} lists all
$7308$ selected presentations, including $3654$ arc rows
and $17$ further presentations. It identifies a public evaluation
source for $21$ presentations and a draft proof for the remaining
$7287$. These counts include repeated presentations and classical
reductions. The direct checks are numerical, and absence of a
public reference is not a priority assertion.

%% file: simultaneous.tex
\section{Five exact inputs from a single field}
A different way of reading Theorems~\ref{main:C} and \ref{main:D} is to hold the CM field fixed while varying the summand. This is useful when the modular argument is no longer on the imaginary axis. An integer $N$ on the axis cannot label such a point. A primitive quadratic form can.

\begin{proposition}
Each row of the following table defines a first-moment evaluation in the indicated theorem. In the fourth column the interval encloses the chosen inverse $x$. The last column gives the right side after multiplication by $\pi$.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
Line& $(a,b,c)$&$u$& $x$ & multiplier\\\midrule
VII-2a&$(6,-5,3)$&$5/12$&$(41,42)$&$Q$\\
VII-2b&$(34,-3,17)$&$3/68$&$(0.2504,0.2505)$&$Q$\\
VIII-6&$(42,-1,7)$&$1/84$&$(3.008,3.009)$&$Q$\\
VII-14b left&$(34,-19,3)$&$19/68$&$(0.511,0.512)$&$Q$\\
VII-14b right&$(21,-17,4)$&$17/42$&$(0.775,0.776)$&$Q-\rho\beta(3u-1)/(vg)$\\\bottomrule
\end{tabular}
\end{center}
Here $\tau$ is the upper root of $a\tau^2+b\tau+c=0$, $u=\Re\tau$, $v=\Im\tau$, $R(x)=X_\ell(\tau)$, and $A$ is given by \eqref{eq:cm-A} with the prescribed lift. In each row every open subinterval of the lift contains infinitely many inputs with this same CM field.
\end{proposition}
\begin{proof}
The five values $4ac-b^2$ are $47,49\cdot47,25\cdot47,47,47$. Thus $\tau\in\mathbb Q(\sqrt{-47})$. The pairs $(-b/(2a),c/a)$ give the real part and squared norm. Substituting in each circle equation locates the lift, with the correct side of $1/3$ in the last two rows. The indicated brackets follow by comparing $R$ at the two endpoints with the eta value. The product bound of Section~\ref{sec:cert} can be used with exponents through $1000$, since $|q|<0.58$ here. The omitted geometric tail is at most $0.58^{1001}/(1-0.58)$ for the pentagonal sum. These checks are also recorded in the companion supplement XVI. The brackets are inside the strict intervals. The two cited theorems now give the evaluations.

Write $h$ for the rational centre of any of these circles and $\tau_0$ for its listed point. The numbers
\[
 h+(\tau_0-h)\frac{1+t\sqrt{-47}}{1-t\sqrt{-47}},\qquad t\in\mathbb Q,
\]
lie in the same field, remain on that circle, and are dense there by stereographic projection. Keep the points in the indicated open arc. They have rational real part. Strict monotonicity of the inverse pullback gives distinct $x$ there. For each row the first summand after the constant term is a nonconstant rational function of $x$, so only finitely many such $x$ can yield any fixed sequence.
\end{proof}
The counting and common-field tests of the companion study XVI begin with these same inputs. They require no assumption that different modular transformations always lead to inequivalent identities.

%% file: Iplus.bbl
\begin{thebibliography}{99}
\bibitem{SL} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c, \emph{Seven Lines of Trinomial Series for $1/\pi$ and Their Ramanujan--Sato Evaluations}, Hexagon preprint, 27 December 2026, \href{https://hexagonmath.org/2612.09664v1}{\nolinkurl{2612.09664v1}}. Code archive, \doi{10.5281/zenodo.25697879}.
\bibitem{CCY} J. M. Campbell, S. Cooper and D. Ye, \emph{Quadratic irrational analogues of Ramanujan's series for $1/\pi$}, preprint, \arxiv{2602.09352v1}, 10~February 2026. \doi{10.48550/arXiv.2602.09352}.
\bibitem{HSY} T. Huber, D. Schultz and D. Ye, \emph{Ramanujan--Sato series for $1/\pi$}, Acta Arith. \textbf{207} (2023), no.~2, 121--160. \doi{10.4064/aa220621-19-12}.
\bibitem{CCL} H. H. Chan, S. H. Chan and Z.-G. Liu, \emph{Domb's numbers and Ramanujan--Sato type series for $1/\pi$}, Adv. Math. \textbf{186} (2004), no.~2, 396--410. \doi{10.1016/j.aim.2003.07.012}.
\bibitem{Ono} K. Ono, \emph{The web of modularity: arithmetic of the coefficients of modular forms and $q$-series}, CBMS Regional Conference Series in Mathematics \textbf{102}, American Mathematical Society, Providence, RI, 2004. \doi{10.1090/cbms/102}.
\bibitem{AL} A. O. L. Atkin and J. Lehner, \emph{Hecke operators on $\Gamma_0(m)$}, Math. Ann. \textbf{185} (1970), 134--160. \doi{10.1007/BF01359701}.
\bibitem{vHvSZ25} M. van Hoeij, D. van Straten and W. Zudilin, \emph{A hyperelliptic saga on a generating function of the squares of Legendre polynomials}, J. Exp. Math. \textbf{1} (2025), no.~2, 278--305. \doi{10.56994/JXM.001.002.005}.
\bibitem{MPVII} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya, \emph{Nine series of Sun for $1/\pi$ with squares of trinomial coefficients}, Hexagon preprint, December 2026. \href{https://hexagonmath.org/2612.07950v1}{\nolinkurl{2612.07950v1}}.
\bibitem{Zud14} W. Zudilin, \emph{A generating function of the squares of Legendre polynomials}, Bull. Aust. Math. Soc. \textbf{89} (2014), no.~1, 125--131. \doi{10.1017/S0004972713000233}.
\bibitem{CWZ} S. Cooper, J. G. Wan and W. Zudilin, \emph{Holonomic alchemy and series for $1/\pi$}, \arxiv{1512.04608}, especially Remark 3.3.
\bibitem{Ram} S. Ramanujan, \emph{Modular equations and approximations to $\pi$}, Quart. J. Pure Appl. Math. \textbf{45} (1914), 350--372, especially (40)--(42).
\bibitem{Sun14} Z.-W. Sun, \emph{On sums related to central binomial and trinomial coefficients}, in Combinatorial and Additive Number Theory: CANT 2011 and 2012, Springer Proc. Math. Stat. \textbf{101}, Springer, New York, 2014, pp.~257--312. \doi{10.1007/978-1-4939-1601-6_18}.
\bibitem{SunList} Z.-W. Sun, \emph{List of conjectural series for powers of $\pi$ and other constants}, preprint, \arxiv{1102.5649v47}, 2014. \doi{10.48550/arXiv.1102.5649}.
\bibitem{Hughes} T. B. Hughes, \href{https://mathdiscoveries.org/results/arxiv-2009-04379-sun-series-ix1}{\emph{An Elementary Proof of Zhi-Wei Sun's Type-IX Series (IX1) for $1/\pi$ via Even-Pencil Rotation and Rational Pullbacks}}, version 3, 19 December 2026, §4, Theorem 11. \doi{10.5281/zenodo.25408801}.
\bibitem{Sun23} Z.-W. Sun, \emph{Some new series for $1/\pi$ motivated by congruences}, Colloq. Math. \textbf{173} (2023), no.~1, 89--109. \doi{10.4064/cm9017-2-2023}. Conjecture numbers refer to \arxiv{2009.04379v4}.
\bibitem{MPIX} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya, \emph{Seven series for $1/\pi$ of types IX and X}, Hexagon preprint, December 2026. \href{https://hexagonmath.org/2612.07949v1}{\nolinkurl{2612.07949v1}}.
\bibitem{Atlas} Ceruicis, \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas}{\emph{Pi Atlas}}, public repository. Notes on \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas/blob/main/notes/sun_vii_ix_complete_zh.md}{VII and IX}, \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas/blob/main/notes/sun_vii7_square_zh.md}{VII7} and \href{https://github.com/Ceruicis/reciprocal-of-pi-atlas/blob/main/notes/sun_viii_five_zh.md}{five additional VIII series}, consulted 27 December 2026.
\bibitem{K3II} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya, \emph{Trinomial K3 surfaces and mirror coordinates}, companion manuscript, 2026.
\bibitem{MPVIII} V. Men\dj{}u\v{s}i\'c and S. Pineda Montoya, \emph{Sun's series of type VIII and a modular form of level $30$}, Hexagon preprint, December 2026. \href{https://hexagonmath.org/2612.07960v1}{\nolinkurl{2612.07960v1}}.
\bibitem{Sun20} Z.-W. Sun, \emph{New series for powers of $\pi$ and related congruences}, Electron. Res. Arch. \textbf{28} (2020), no.~3, 1273--1342. \doi{10.3934/era.2020070}. Conjecture numbers refer to \arxiv{1911.05456v10}.
\end{thebibliography}
